\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,xcolor}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,
  urlcolor=blue!50!black,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Attractor invariants and cohomological purity for consistent dimers},
  pdfauthor={Yexu Xing},pdflang={en}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\LL}{\mathbb L}
\newcommand{\OO}{\mathcal O}
\newcommand{\cR}{\mathcal R}
\newcommand{\one}{\mathbf 1}
\newcommand{\ssm}{\mathrm{ss}}
\newcommand{\dual}{^{\vee}}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\RHom}{RHom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Exp}{Exp}
\DeclareMathOperator{\Crit}{Crit}
\DeclareMathOperator{\Tot}{Tot}
\DeclareMathOperator{\Perf}{Perf}
\DeclareMathOperator{\rk}{rk}
\newcommand{\cM}{\mathcal M}
\newcommand{\cB}{\mathcal B}
\newcommand{\IC}{\mathrm{IC}}
\newcommand{\vic}{\mathrm{IC}^{\mathrm{vir}}}
\newcommand{\ph}{\phi^{\mathrm{mon}}}
\newcommand{\pH}{{}^p\!H}
\newcommand{\BPS}{\mathrm{BPS}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\cH}{\mathcal H}
\newcommand{\cV}{\mathcal V}
\newcommand{\cX}{\mathcal X}
\newcommand{\vir}{\mathrm{vir}}
\newcommand{\GLn}{\GL_n(\C)}
\title{Attractor invariants and cohomological purity\\for consistent dimers}
\author{Yexu Xing}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We compute the attractor Donaldson--Thomas invariants of reduced
consistent dimers whose matching polygon has an interior lattice point.
We identify the diagonal BPS sheaves for stability generic for the
all-ones vector and compute the direct images on strip rays for every
stability parameter. We prove relative purity of the BPS direct images
and establish half-Tate purity and parity for BPS cohomology and the
critical cohomology of semistable stacks. For every dimension vector,
refining stability adds a nonnegative sum of Lefschetz characters to
the BPS Poincar\'e polynomial. We factor the framed series into a point
contribution, strip factors and a quantum theta function, and prove
positivity after removing the point contribution. These results prove
Descombes's attractor conjecture for the dimers above and Conjecture~3.1
of Davison, Ongaro and Szendr\H oi for coloured plane partitions of
every finite abelian subgroup of $\mathrm{SL}_3(\mathbb C)$.
We prove a version of their refined Conjecture~4.7 using the skew
wall-crossing product and give a counterexample to the version using
the multiplication in their Definition~4.3.
\end{abstract}

\section{Introduction and main results}\label{sec:statement}
The attractor Donaldson--Thomas invariant of a consistent dimer
takes the same value at $\delta,2\delta,3\delta,\ldots$, where
$\delta$ is the all-ones dimension vector~\cite[Proposition 3.5(i)]{Des}.
For reduced dimers on the torus whose matching polygon has an
interior lattice point, we explain this constancy at the level of
sheaves. At a stability parameter generic for $\delta$, the moduli
space of stable Jacobi modules of dimension $\delta$ is a toric
crepant resolution $Y$. Write $E_x$ for the module at $x\in Y$.
Among the direct sums
\[
 E_{x_1}\oplus\cdots\oplus E_{x_n},\qquad x_1,\ldots,x_n\in Y,
\]
only those with $x_1=\cdots=x_n$ contribute to the
Bogomol'nyi--Prasad--Sommerfield (BPS) sheaf. The stalk vanishes if two of the points differ,
even when they lie in the same exceptional fibre. On the
small diagonal the sheaf is the normalized intersection complex
of $Y$, so the BPS cohomology is independent of $n$ in every degree.

The off-diagonal terms are governed by the way parallel zigzag
paths divide the torus into strips. We prove that the only
contributions come from vertex simples and nonempty proper intervals
of consecutive strips, as conjectured by Descombes~\cite[Conjecture 3.9]{Des}. At a suitable weight on each strip ray, the semistable critical stack
is the quotient of a matrix space by conjugation. Comparison with
the one-loop quiver explains why only the primitive vector on that
ray contributes.

The diagonal terms give a power of the MacMahon function in the
generating series for crystals. Dividing out this factor leaves a
series with nonnegative coefficients. The key is to choose a path
through stability space for each coefficient so that every wall
crossed contributes with the required sign. For coloured plane
partitions this argument applies to every finite abelian subgroup
of $\mathrm{SL}_3(\C)$, including those whose polygon has no
interior lattice point.

\newpage
\begingroup
\linespread{1.00}\selectfont
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\subsection{The dimer}
Work over $\C$ and let $\N=\{0,1,\ldots\}$. Our hypotheses for the dimer results are as follows.
\begin{enumerate}
\item[(H1)] A finite connected bipartite graph is embedded cellularly in an oriented two-torus. Its nodes have valence at least three. The dual quiver $Q$ has vertices $Q_0$, arrows $Q_1$ directed with the black node on the left, and faces $Q_2$ bounded by directed cycles. There is a consistent charge $r:Q_1\to\R_{>0}$ satisfying
\[
 \sum_{a\in F}r(a)=2\quad(F\in Q_2),\qquad
 \sum_{a\text{ incident to }j}(1-r(a))=2\quad(j\in Q_0),
\]
counting incidences.
\item[(H2)] A perfect matching is an indicator $P:Q_1\to\{0,1\}$ with $\sum_{a\in F}P(a)=1$ on each face. Fix one matching $P_{\rm ref}$. The matching polygon
\[
 \Delta=\operatorname{conv}\{[P-P_{\rm ref}]:P\text{ a perfect matching}\}
 \subset H^1(\mathbb T^2,\R)
\]
is two-dimensional and has $i\ge1$ interior lattice points. Write $b$ for the number of boundary lattice points, using the integral cohomology lattice.
\end{enumerate}
The differences in (H2) are cellular cocycles. Existence of matchings follows from (H1), as recalled in Section~\ref{sec:thin}. Changing $P_{\rm ref}$ translates the polygon. These conventions are those of \cite[Section 2.2]{Des} and \cite[Section 2]{BCQ}. We use the reduced convention throughout, so no quadratic face appears.

The potential $W$ is the sum of white face cycles minus the sum of black face cycles, up to cyclic rotation, as in~\cite[Definition 2.3]{Des}. With black on the left the convention of~\cite[Section 2.2]{BCQ} gives the opposite overall sign, which leaves the Jacobi ideal unchanged. The Jacobian algebra is
$J=\C Q/(\partial_a W:a\in Q_1)$, where $\partial_a$ deletes each occurrence of $a$ in turn and reads the complementary path starting just after it. Path products act from right to left. Denote the length-zero path at $j$ by $\varepsilon_j$. We use all finite-dimensional left modules. A module $M$ consists of spaces $M_j$ of dimensions $d_j$ and maps $M_a:M_j\to M_k$ for $a:j\to k$ satisfying the relations. We call $d=(d_j)_{j\in Q_0}$ its dimension vector. Let $e_j$ be the coordinate vectors, $\one_S=\sum_{j\in S}e_j$ for $S\subseteq Q_0$, and $\delta=\one_{Q_0}$. We use $|d|=\sum_j d_j$ and $f\cdot d=\sum_j f_jd_j$ for dimension and framing vectors. Unless otherwise specified, these vectors lie in $\N^{Q_0}$ and are ordered componentwise. A constant dimension vector is a multiple of $\delta$. A module over the path algebra before imposing the relations will be called a $Q$-representation.

\subsection{Strips}
A zigzag walks along edges of the bipartite graph, taking the extreme right turn at black nodes and the extreme left at white nodes. Compare \cite[Definition 2.4 and (2.15)]{Des}. Relative to \cite[Section 2.2 and Definition 3.1]{HN} we reverse both the zigzag orientation and the sign of the matching height change. This preserves the side correspondence. For a side $z$ of lattice length $K_z$, the two corner matchings differ on $K_z$ disjoint parallel zigzags \cite[Propositions 3.5--3.6]{HN}. These divide the torus into strips indexed cyclically by $\Z/K_z\Z$, where the length of an edge is one less than its number of lattice points. We identify a strip with the set of quiver vertices in its interior when forming dimension vectors. For distinct $k,k'$ in this cyclic set let $\alpha^z_{[k,k')}$ be the indicator of the union of the strips starting at $k$ and stopping just before $k'$ in cyclic order. All proper nonempty intervals are used, so reversing the indexing has no effect on the list.

\subsection{Stability}
For real vectors $u,d$ indexed by $Q_0$ define
\begin{equation}\label{eq:skew}
 \theta_d(u)=\langle u,d\rangle
 =\sum_{a:j\to k}(u_k d_j-u_j d_k).
\end{equation}
Put $\chi_Q(u,d)=\sum_j u_jd_j-\sum_{a:j\to k}u_jd_k$ and $\chi(d)=\chi_Q(d,d)$. Then $\langle u,d\rangle=\chi_Q(u,d)-\chi_Q(d,u)$. Write $R=\{d\in\R^{Q_0}:\theta_d=0\}$ for the radical. In particular $\theta_\delta=0$ since incoming and outgoing arrows alternate.

A weight $\tau$ is a real linear form. Its integral kernel is $\ker\tau\cap\Z^{Q_0}$, and $d^\perp$ denotes the space of weights vanishing on $d$. For $\tau\in d^\perp$, a representation of dimension $d$ is $\tau$-semistable if $\tau(\dim N)\le0$ for every subrepresentation $N$, and stable if the inequality is strict for every nonzero proper $N$. For $0\ne u\in\N^{Q_0}$ the slope is $\mu_\tau(u)=\tau(u)/|u|$. At arbitrary slope we subtract $\mu_\tau(u)|\cdot|$ from the weight when testing a representation of dimension $u$. This is the submodule sign of \cite[(2.14)]{MP}, with skew form as in \cite[(2.8)]{Des}. For $d\in\N^{Q_0}\setminus\{0\}$ call $\tau\in d^\perp$ admissible if for every integral vector $0\le u\le d$,
\begin{equation}\label{eq:perturb}
 u\notin\Q d\ \Longrightarrow\ \tau(u)\ne0,\qquad
 \theta_d(u)\ne0\ \Longrightarrow\ \tau(u)\theta_d(u)>0 .
\end{equation}

\subsection{Coefficients}
We use compactly supported cohomology as in \cite[(2.4)--(2.13) and Remarks 2.1--2.2]{Des}. Brackets denote alternating classes in the Grothendieck ring of monodromic mixed Hodge structures with virtual Tate twists and the classes of general linear groups inverted. For a variety $U$, write $[U]=[H_c^\bullet(U,\Q)]$. Write $\LL=[\A^1]$. We expand $(1-\LL^{-j})^{-1}$ in negative weights for $j>0$ and use the half-Tate class $\LL^{1/2}$ given by the vanishing cycles of the one-variable square. For the weight realization $\sum_{k,l}(-1)^k y^l\dim\operatorname{Gr}^W_l H^k$, the classes $\LL$ and $\LL^{1/2}$ give $y^2$ and $-y$, respectively. Put
\[
 V_d=\bigoplus_{a:j\to k}\Hom(\C^{d_j},\C^{d_k}),\qquad
 G_d=\prod_{j\in Q_0}\GL_{d_j}(\C),\qquad f_d(B)=\Tr W(B).
\]
Write $B=(B_a)_a$ for a representation in $V_d$. Here $(g B)_a=g_k B_a g_j^{-1}$, and the trace is taken termwise. The semistable open $V_d^{\tau\text{-}\ssm}$ tests subrepresentations before imposing the relations. The critical scheme on it parametrizes semistable $J$-modules, by differentiating the trace in every arrow direction. For monodromic vanishing cycles with $\phi^{\rm mon}_0\Q=\Q$, use the stack coefficient
\begin{equation}\label{eq:virtual}
 A_\tau(d)=\LL^{(\dim G_d-\dim V_d)/2}
 \frac{[H_c^\bullet(V_d^{\tau\text{-}\ssm},\phi^{\rm mon}_{f_d}\Q)]}{[G_d]} .
\end{equation}
In particular $[\GL_l]=\LL^{l^2}\prod_{j=1}^l(1-\LL^{-j})$.

For $v$ primitive (the entries have greatest common divisor one) and $h\ge1$, take $\tau$ admissible for $hv$. The attractor invariants $\Omega_*(mv)$ for $1\le m\le h$ are determined by the ray identity
\begin{equation}\label{eq:ray}
 1+\sum_{m=1}^h A_\tau(mv)s^m
 =\Exp\left(\frac{\sum_{m=1}^h\Omega_*(mv)s^m}{\LL^{1/2}-\LL^{-1/2}}\right)
 \pmod {s^{h+1}} .
\end{equation}
Here $\Exp$ is the plethystic exponential given by graded symmetric powers, as in \cite[Theorem A and (6)--(7)]{DM}. In the weight realization it sends $f(s,y)$ with zero constant term in $s$ to $\exp(\sum_{l\ge1}f(s^l,y^l)/l)$.

Equation \eqref{eq:ray} uses cohomological integrality \cite[Theorem A]{DM} on the slope-zero ray, with the compact-support convention \cite[(2.13) and Remark 2.2]{Des}. The potential has a cut since a matching meets every face once. To pass from the finite sign test to a generic perturbation, move from $\theta_{hv}$ a small positive fraction towards $\tau$ and perturb further within $v^\perp$ off the other integral hyperplanes, keeping all signs on the finite box. Rescaling gives a perturbation in each smaller degree. This changes no semistable open through degree $h$. The only dimension vectors of slope zero after this last perturbation are multiples of $v$, hence pairwise skew-orthogonal as required for integrality.

We use perturbation independence as in \cite[after (2.7)]{Des}. Indeed the ordered factorization proof of \cite[Theorem 3.7]{MP} works with these classes. To compare through $s^h$ we discard all monomials of dimension $a\not\le hv$, so only finitely many degrees enter the factorizations. In the Lie algebra of the weight-zero factor for $\theta_v$, the terms off the $v$-ray form an ideal. If two degrees $a,b'$ there add to $lv$, then $\langle a,b'\rangle=l\theta_v(a)=0$, so their bracket vanishes by \cite[(2.9)]{Des}. Projecting the logarithm of the ordered product onto the ray therefore retains only the factor on that ray. In particular, if $v$ is radical, any generic weight on this ray may be used.

\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
\subsection{The attractor formula}
\begin{theorem}\label{thm:main}
Under \textup{(H1)--(H2)}, for every $0\ne d\in\N^{Q_0}$ the attractor class in \eqref{eq:ray} is
\[
 \Omega_*(d)=
 \begin{cases}
 1 & d=e_j,\ j\in Q_0,\\
 \LL^{3/2}+(b-3+i)\LL^{1/2}+i\LL^{-1/2}
     & d=n\delta,\ n\ge1,\\
 \LL^{1/2} & d=n\delta+\alpha^z_{[k,k')},\ n\in\N,\ k\ne k',\\
 0 & \text{otherwise}.
 \end{cases}
\]
The third case ranges over all sides $z$ and all distinct indices in $\Z/K_z\Z$. The cases are disjoint and the strip labels in the third case are unique.
\end{theorem}

The proof concludes in Section~\ref{sec:count}. This is the formula of \cite[Conjecture 3.9, (3.48)]{Des} under the stated hypotheses. Here we use the diagonal calculation of~\cite[Proposition 3.5(i)]{Des}. Theorem~\ref{thm:diagonal} below also recovers it from the BPS sheaf. The vertex term is the ordinary one-vertex calculation. Our task is to exclude other classes and calculate the full contribution on each strip ray, including possible higher multiples.

\paragraph{Method.}
The determinant in \cite[Sections 2--3]{Xing} reduces vanishing in several families to equal multiplicities on proper supports. The remaining difficulty is to exclude a fixed quotient along a divisor for such supports. We show in Section~\ref{sec:height} that a height increasing on the live arrows gives opposite signs when computed by semistability and by summing around faces. For radical vectors the same determinant detects stable factors at a wall of the thin moduli space. In Section~\ref{sec:wall} we use the wall classification of Ishii and Ueda to identify the entire strictly semistable locus. The interior lattice point rules out a contracted edge with four boundary corners forming a unimodular parallelogram. Section~\ref{sec:local} reduces the semistable extensions over that divisor to a Kronecker representation with a commuting matrix. The rigid Kronecker pair and the transpose orbit differential appeared for even cyclic quotients in \cite[Section 4.3]{Xing}. Here the local tilting functor produces the pair for every strip wall. This calculation includes nilpotent values of the matrix. Descombes's invertible-sector calculation \cite[Proposition 3.6]{Des} motivates the strip labels, but is not needed for the proof.

\begin{example}\label{ex:cyclic}
For the cyclic quotient $\frac1N(1,2,-3)$ with $N\ge7$ and $\gcd(N,6)=1$, the McKay quiver has vertices $\Z/N\Z$ and steps $1,2,-3$. It is the triangular grid modulo the kernel of $(a,b)\mapsto a+2b\bmod N$, with charge $2/3$ on every arrow. Its triangle has lattice area $N/2$ and primitive sides, as verified in Section~\ref{sec:count}. Thus the only off-diagonal contributions are vertices, and the weight polynomial at every positive multiple of $\delta$ is
\[
 -y^3-\tfrac{N-1}{2}(y+y^{-1}).
\]
\end{example}

\subsection{Purity away from the radical}

A weight $\theta\in d^\perp$ is $d$-general if
$\theta(u)\ne0$ whenever $0\le u\le d$ is integral and $u\notin\Q d$.
On this finite box every real weight admits a rational replacement with
the same signs and zeros, by density in the rational subspace cut out by
the equalities.

Let $\cM_\theta(d)$ be the good quotient of
$V_d^{\theta\text{-}\ssm}$ by $G_d$, using a rational replacement
and clearing denominators. The character for an integral weight is
$g\mapsto\prod_j\det(g_j)^{-\theta(e_j)}$. Closed points of $\cM_\theta(d)$ record
polystable representations, the direct sums of stable factors of
weight zero, before imposing the relations. The trace descends
to a function $\bar f_{\theta,d}$ on this space. For a pure-dimensional variety $U$ of
dimension $r$, let $\IC_U$ denote the rational perverse intersection
complex, with its Hodge module structure. Write $\pH^j$ for perverse
cohomology. We use cohomological shifts $H^j(K[a])=H^{j+a}(K)$,
and $(a)$ denotes the Tate twist of weight $-2a$. In graded objects
$\LL^{1/2}$ has weight and degree one. Thus $\mathsf T=\LL^{1/2}[1]$ has
degree zero. With $\IC_U|_{U_{\rm sm}}=\Q[r]$, set
\[
 \vic_U=\IC_U\otimes\mathsf T^{-r},\qquad
 \vic_U|_{U_{\rm sm}}=\Q\otimes\LL^{-r/2}.
\]
On a smooth stack we use the latter formula with its stack dimension.
We take perverse-exact monodromic vanishing cycles at zero on the
ordinary complex and then restore the virtual twist. We view the result on the ambient space by extension by zero. Graded duals
are given by $(E^\vee)^k=(E^{-k})^*$. Thus $\LL^{a/2}=\mathsf T^a[-a]$ for $a\in\Z$.
We call a graded object pure of half-Tate type if its degree $k$ part
is a direct sum of the degree $k$ lines of $\LL^{k/2}$.
Set
\[
 \cB_\theta(d)=
 \begin{cases}
  \ph_{\bar f_{\theta,d}}\vic_{\cM_\theta(d)}
       &\text{if there is a stable point},\\
  0 &\text{otherwise},
 \end{cases}
 \qquad
 \BPS_\theta(d)=H^\bullet(\cM_\theta(d),\cB_\theta(d)).
\]
The stable open is tested before imposing the Jacobi relations.
For a $d$-general weight a sign-preserving perturbation as in
Section~\ref{sec:pure} gives the BPS sheaf of~\cite[Section 4.2]{DM}.
We keep this definition on walls without assuming integrality there.
Verdier self-duality identifies ordinary cohomology with the graded
dual of compactly supported cohomology.

\begin{corollary}\label{cor:pure}
Under \textup{(H1)--(H2)}, let $d\in\N^{Q_0}\setminus R$ and let $\theta$ be
any $d$-general weight. The normalized $\mathrm{BPS}_\theta(d)$ is pure
of half-Tate type. More precisely, for some $b_k\in\N$ we have
\begin{equation*}
 \mathrm{BPS}_\theta(d)\cong
 \bigoplus_{k\equiv 1-\chi_Q(d,d)\pmod 2}
       (\LL^{k/2})^{\oplus b_k}
\end{equation*}
as graded monodromic mixed Hodge structures. The same purity and parity
hold with compact supports.
\end{corollary}

Arg\"uz and Bousseau discuss the toric attractor conjecture in
\cite[Example 1.10]{AB}. Their numerical nonnegativity and scattering
diagram comparison apply here. The proof of Corollary~\ref{cor:pure}
in Section~\ref{sec:pure} uses the emptiness in
Proposition~\ref{prop:nonrad} to control individual cohomological degrees.

\subsection{The diagonal and purity in all dimensions}
A weight $\sigma\in\delta^\perp$ is called thin generic if it is $\delta$-general.
The fine moduli space $Y_\sigma$ of stable $J$-modules of dimension $\delta$
is a smooth toric threefold. We recall its construction in
Section~\ref{sec:thin}. Write $E_x$ for the module at $x\in Y_\sigma$.

\begin{theorem}\label{thm:diagonal}
Under \textup{(H1)--(H2)}, let $\sigma$ be thin generic and $n\ge1$.
The map $\Delta_n:Y_\sigma\to\cM_\sigma(n\delta)$ sending $x$ to
$[E_x^{\oplus n}]$ is a closed immersion, and there is an isomorphism
of monodromic mixed Hodge modules
\[
 \cB_\sigma(n\delta)\cong\Delta_{n,*}\vic_{Y_\sigma}.
\]
In particular
\[
 H_c^\bullet(\cM_\sigma(n\delta),\cB_\sigma(n\delta))\cong
 \LL^{-3/2}\otimes H_c^\bullet(Y_\sigma,\Q)
 \cong \LL^{3/2}\oplus(\LL^{1/2})^{\oplus(b+i-3)}
              \oplus(\LL^{-1/2})^{\oplus i}.
\]
\end{theorem}

The weight need not be $n\delta$-general. The proof in
Sections~\ref{sec:pairs} and~\ref{sec:diag} treats two kinds of
polystable module. At a sum supported at distinct points, the transverse
Hessian pairs the two directions between disjoint groups of points.
At a single point, the dimer gives a three-loop quiver with extra pairs
of arrows. We compare vanishing cycles on the singular quotients by
using smooth framed spaces and the fibre bound of Meinhardt and
Reineke~\cite[Theorem 2.2]{MR}.

For $d\ne0$ and $\theta\in d^\perp$ put
\[
 \cX_\theta(d)=[V_d^{\theta\text{-}\ssm}/G_d],\qquad
 \cH_\theta(d)=H_c^\bullet(\cX_\theta(d),\ph_{f_d}\vic_{\cX_\theta(d)})\dual.
\]
The trace on the stack is again denoted by $f_d$. The stack has
dimension $-\chi(d)$ when nonempty and $A_\theta(d)=[\cH_\theta(d)^\vee]$,
as explained in Section~\ref{sec:count}. At $\theta=0$ the spaces
$\cH_0(d)$, together with the unit in dimension zero, form the
underlying graded vector space of the critical cohomological Hall algebra.

\begin{theorem}\label{thm:all}
Under \textup{(H1)--(H2)}, for every $d\ne0$ and every $\theta\in d^\perp$
the following objects are pure of half-Tate type, with the indicated
congruences for their nonzero degrees $k$ given below.
\[
 \begin{array}{ll}
 \cH_\theta(d) & k\equiv\chi(d)\pmod 2,\\
 H^\bullet(\cM_\theta(d),\cB_\theta(d)),\
 H_c^\bullet(\cM_\theta(d),\cB_\theta(d)) & k\equiv1-\chi(d)\pmod 2.
 \end{array}
\]
\end{theorem}

For abelian McKay quivers whose exceptional locus maps to the origin,
Davison, Ongaro and Szendr\H oi prove stack purity and parity in
\cite[Theorem 4.9]{DOS}. In Section~\ref{sec:all} we use a different
stability parameter in each dimension, then apply cohomological wall
crossing twice. The proof of Corollary~\ref{cor:pure} is independent
of the diagonal calculation.

\subsection{Variation of stability}
Write $p_{\theta,d}:\cX_\theta(d)\to\cM_\theta(d)$ for the good
moduli space map, sending a semistable representation to its
$\theta$-polystable class. The projective map
$q_{\theta,d}:\cM_\theta(d)\to\cM_0(d)$ takes the ordinary
semisimplification as a $Q$-representation. The point $0\in\cM_0(d)$
is the class with all arrows zero. For $\theta,\theta'\in d^\perp$
we say $\theta'$ refines $\theta$ if $\theta'(a)\theta(a)>0$
for all integral $0\le a\le d$ with $\theta(a)\ne0$. Put
\[
 P_{\theta,d}(z)=\sum_{k\in\Z}\dim H^k(\cM_\theta(d),\cB_\theta(d))z^k,
 \qquad [r]_z=\sum_{j=0}^r z^{2j-r}\quad(r\in\N).
\]
Here $P_{\theta,d}(z^{-1})$ records compact supports. In
Example~\ref{ex:wall}, refinement raises the total dimension from
zero to nine although both weights admit stable $Q$-representations.

\begin{theorem}\label{thm:walls}
Under \textup{(H1)--(H2)}, let $d\ne0$ and $\theta,\theta'\in d^\perp$.
\begin{enumerate}
\item If $d\notin R$, then $\cB_\theta(d)$ is supported over the
zero-arrow class in $\cM_0(d)$. For the first Chern class $\ell$
of a $q_{\theta,d}$-ample line bundle and $j\ge0$ one has
\[
 \ell^j:H^{-j}(\cM_\theta(d),\cB_\theta(d))
 \xrightarrow{\ \sim\ }H^{j}(\cM_\theta(d),\cB_\theta(d))(j).
\]
\item If $d\in R$ and both weights are $d$-general, there is a
noncanonical isomorphism on the affine quotient
\[
 Rq_{\theta,d,*}\cB_\theta(d)\cong Rq_{\theta',d,*}\cB_{\theta'}(d).
\]
\item For every $d\ne0$, every $\theta\in d^\perp$ and every $j\in\Z$,
$\pH^j(Rq_{\theta,d,*}\cB_\theta(d))$ is pure of weight $j$.
More precisely, for any strip vector $v=n\delta+\one_S$ in the third
case of Theorem~\ref{thm:main}, there is a closed immersion
$\iota_v:\A^1\hookrightarrow\cM_0(v)$ such that for every $m\ge1$ and
every $\theta\in v^\perp$,
\begin{equation}\label{eq:relstrip}
 Rq_{\theta,mv,*}\cB_\theta(mv)\cong
 \begin{cases}
  \iota_{v,*}\vic_{\A^1} & m=1,\\
  0 & m>1 .
 \end{cases}
\end{equation}
For nonconstant $d\in R$ on none of these rays the direct image
vanishes for every weight.
\item For every $d\ne0$, if $\theta'$ refines $\theta$, then
\[
 P_{\theta',d}(z)-P_{\theta,d}(z)=\sum_{r\ge0} c_r[r]_z,
 \qquad c_r\in\N,\qquad c_r=0\ \text{for }r\gg0 .
\]
The difference vanishes for nonconstant $d\in R$. For $d=n\delta$ with $n\ge1$,
\begin{equation}\label{eq:wall-diag}
 P_{\theta,n\delta}(z)=z^{-3}+(b-3)z^{-1}+k_{\theta,n}[1]_z,
 \qquad 0\le k_{\theta,n}\le i .
\end{equation}
Here $k_{0,n}=0$, $k_{\theta,n}=i$ for $\delta$-general $\theta$,
and $k_{\theta,n}$ increases weakly under refinement.
\end{enumerate}
\end{theorem}

Outside $R$ the difference formula gives monotonicity of primitive
Lefschetz multiplicities. On the diagonal the polynomial itself is
asymmetric, but every change is a multiple of $z^{-1}+z$.
In Section~\ref{sec:wallsBPS} we first compare general weights by
wall crossing. A flag estimate on an open subset of the affine
quotient then gives the comparison with zero stability.

\subsection{Cyclic representations and crystals}
Let $f=(f_j)_{j\in Q_0}$ be a vector of nonnegative integers and
$i_1,\ldots,i_s$ a list containing $f_j$ copies of each $j$.
A cyclic representation is generated by labelled vectors at the
vertices $i_1,\ldots,i_s$. Let $C_{f,d}$ denote their moduli space
for $Q$, with the framing source fixed, and put
$\cV_{f,d}=\ph_{\Tr W}\vic_{C_{f,d}}$.
A crystal at $j$ is a finite set of path classes starting at $j$,
modulo the binomial Jacobi relations, closed under taking initial
segments of every representative. Its colour vector counts the paths
by endpoint. Let $c_j(a)$ count crystals of colour vector $a$,
including $c_j(0)=1$. An empty cyclic moduli space contributes zero. For $f=0$ the empty tuple has total colour vector zero.

\begin{theorem}\label{thm:crystal}
Under \textup{(H1)--(H2)}, for any $f,d$ the cohomology
$H_c^\bullet(C_{f,d},\cV_{f,d})$ is pure of half-Tate type, concentrated
in degrees congruent to $f\cdot d-\chi(d)$ modulo two. Its total
dimension is
\[
 \sum_k\dim H_c^k(C_{f,d},\cV_{f,d})
 =\sum_{a_1+\cdots+a_s=d}\prod_{\alpha=1}^s c_{i_\alpha}(a_\alpha).
\]
\end{theorem}

The sum runs over ordered tuples of nonnegative dimension vectors.
For a single framing arrow the signed numerical count appears in
\cite[Corollary 7.3]{MoR} under the consistency conditions there,
and in~\cite[(4.27)]{MP}. For the abelian quotients considered in
\cite[Corollary 4.10]{DOS}, single-framing purity and parity are known.
Section~\ref{sec:frames} uses the parity of Theorem~\ref{thm:all} to pass
from the local Euler numbers to total dimensions for labelled framings.

\subsection{Reduced series and coloured plane partitions}\label{sub:reduced}
Use commuting variables $x=(x_j)_{j\in Q_0}$, with
$x^d=\prod_j x_j^{d_j}$. Put
\[
 M(u)=\prod_{n\ge1}(1-u^n)^{-n},\qquad
 Z_f(x,t)=\sum_{d,k}\dim H^k(C_{f,d},\cV_{f,d})\,t^k x^d
\]
for the dimers of \textup{(H1)--(H2)}. We use ordinary cohomology
here, so the compactly supported version replaces $t$ by $t^{-1}$.
Let $\mathcal S$ be the set of vectors in the third case of
Theorem~\ref{thm:main} and $|f|=\sum_j f_j$.

\begin{theorem}\label{thm:factor}
Under \textup{(H1)--(H2)} the series $Z_f$ has a factorization
\begin{equation}\label{eq:classical}
 \frac{Z_f(x,1)}{M(x^\delta)^{|f|(b+2i-2)}}
 =\Theta_{Q,f}(x,1)\prod_{v\in\mathcal S}(1-x^v)^{-f\cdot v}
 \ \in\N[[x]] .
\end{equation}
In the graded factorization~\eqref{eq:refined}, the coefficient of
$x^d$ in $\Theta_{Q,f}(x,t)$ is a nonnegative integral sum of
$[r]_t$ with $r\equiv\chi(d)+f\cdot d\pmod2$.
\end{theorem}

The factor $\Theta_{Q,f}$ records the coefficients of a quantum
theta function for the incoming vertex walls. We construct it in
Section~\ref{sec:positive} and identify it using~\cite[Theorems 2.13
and 3.2]{DMan}. Once this identification is made, the Lefschetz
property of the theta coefficients also follows from Tang's more
general result~\cite[Theorem 7.2]{Tang}. Our independent proof
removes the central rays and chooses a path in weight space for
each coefficient.

Now let $G\subset\mathrm{SL}_3(\C)$ be any finite abelian group,
of order $r$. Write $\Gamma=\widehat G$ additively, with coordinate
characters $a,b',c$ satisfying $a+b'+c=0$. A plane partition is
a finite lower ideal in $\N^3$ for the coordinatewise order.
Colour $(i_1,i_2,i_3)$ by $i_1 a+i_2 b'+i_3 c$ and let
$d(\lambda)\in\N^\Gamma$ count the colours of a partition $\lambda$.
Write $Z^G(x)=\sum_\lambda x^{d(\lambda)}$ and $\delta=\one_\Gamma$.

For the refinement use the McKay quiver on $\Gamma$ with steps
$a,b',c$ and potential given by the difference of the two orders
of traversal in~\cite[(14)]{DOS}. Write $H_G(x,y)$ for the signed
weight series of ordinary normalized cyclic cohomology at the trivial
character and $P_G(x,y)$ for its framed slope-zero counterpart near
the $G$-Hilbert chamber, as defined in Section~\ref{sec:colours}.
Here $q=y^2$ and both weight characters use
$\sum_{k,l}(-1)^k y^l\dim\operatorname{Gr}^W_l E^k$. In $P_G$ we use
$\beta$ with integral kernel $\Z\delta$ near $(r-1,-1,\ldots,-1)$,
and frame $\beta$-semistables of weight zero so that no proper
weight-zero subobject contains the framing. We take the quotient
by ordinary convolution. This agrees with the skew product since
$P_G$ is supported on multiples of $\delta\in R$.

\begin{theorem}\label{thm:colours}
For every such $G$, including those with no interior lattice point,
\[
 \frac{Z^G(x)}{M(x^\delta)^r}\in\N[[x]],\qquad
 \frac{H_G(x,y)}{P_G(x,y)}
 =\sum_{d\in\N^\Gamma}(-y)^{d_0+\chi(d)}h_d(y^2)x^d,
 \qquad h_d(q)\in\N[q^{\pm1}] .
\]
Here $0\in\Gamma$ labels the trivial character and $\chi$ uses the
McKay quiver.
\end{theorem}

The first assertion is Conjecture~3.1 of Davison, Ongaro and
Szendr\H oi~\cite{DOS}. The second proves a version of their
Conjecture~4.7 with the skew product following~\cite[(21)]{DOS}.
The ordinary Euler multiplication printed in their Definition~4.3
gives a different quotient. Example~\ref{ex:printed} computes a
negative coefficient for that convention. We use the equation
numbers of the arXiv version of~\cite{DOS} throughout.

\endgroup

\section{Thin representations and the determinant}\label{sec:thin}
A representation is thin if its dimension vector is $\delta$. For a thin generic weight $\sigma$ we have $\sigma(\one_U)\ne0$ on every nonempty proper vertex subset $U$. We use the determinant construction of \cite[Sections 2--3]{Xing}. We include the argument because we will also apply the determinant to complexes on a compact divisor.

\subsection{Thin moduli}
Write $X=\Spec Z(J)$ for the spectrum of the centre. For a rational thin generic weight $\sigma$, let $Y=Y_\sigma$ be the fine moduli space of $\sigma$-stable thin modules, with one vertex line trivialized. Put $\pi:Y\to X$ for the central character map. Write $\cR=\bigoplus_{j\in Q_0}\cR_j$ for the universal family of vertex lines and $E_x$ for its fibre at $x\in Y$. For an integral weight $\lambda$ of sum zero put
\[
 L_\lambda=\bigotimes_{j\in Q_0}\cR_j^{\otimes\lambda(e_j)}.
\]
This line bundle is independent of a common twist of the vertex lines.

Here are the dimer results we use. A positive consistent charge gives cancellation and algebraic consistency by \cite[Theorem 10.1]{Bock}. The positive fractional matching $r/2$ is a convex combination of perfect matchings by the bipartite matching theorem, so every arrow lies in a perfect matching. Indeed, Hall's condition holds on the positive support by summing weights, and subtracting the smallest weight along a matching and rescaling proves the assertion by induction on the support. Thus the dimer is nondegenerate. The equivalent zigzag consistency criterion is recalled in~\cite[Remark 2.1]{BCQ}. By \cite[Proposition 2.2, Theorems 2.3 and 2.5, Remarks 2.6 and 2.9]{BCQ}, $X$ is the normal affine toric threefold of the cone over $\Delta$ at height one, and $\pi$ is a projective crepant resolution given by a unimodular triangulation. The stability weight in \cite{BCQ,IU} is $-\sigma$. Projection identifies the centre with every vertex corner. The tautological map $J\to\End_Y(\cR)$ is an isomorphism and $\cR$ is tilting. Duality gives an equivalence
\begin{equation}\label{eq:tilt}
 \Phi=\RHom_Y(\cR\dual,-):\Perf(Y)\longrightarrow\Perf(J),
 \qquad \Phi(\OO_x)=E_x .
\end{equation}
Here $\Perf$ denotes perfect complexes and the target uses left modules. Indeed duality preserves generation and reverses the endomorphism algebra. Precomposition with the dual arrow maps gives the original action on the fibres.

For a ray through a lattice point $p$ of the triangulation, denote its prime divisor by $D_p$. On the open orbit of $D_p$ the zero arrows form one perfect matching $P_p$ representing $p$. For $a:j\to k$, the universal arrow is a section of $\cR_k\otimes\cR_j^{-1}$ with divisor
\begin{equation}\label{eq:arrow}
 \operatorname{div}(a)=\sum_p P_p(a)D_p.
\end{equation}
These are \cite[Lemma 2.8, Remarks 2.9 and the divisor formula following Lemma 2.10]{BCQ}, with the squarefree local coordinates of \cite[Section 10, after (10.1)]{IU}. In particular, a prime divisor mapping to a point of $X$ is an interior divisor. Indeed it is a component of the exceptional locus, hence torus invariant, and the minimal cone of the affine fan containing its ray must be three-dimensional.

There are no loops and there are at least three vertices. Take an interior matching from a triangulation as in Section~\ref{sec:thin}. The height constructed in the proof of Lemma~\ref{lem:height} below, using only positive fractional matchings, increases on each arrow outside it, independently of any choice of support. Deleting the matching arrow in a face gives a strictly increasing path of length at least two. The deleted arrow joins the two distinct endpoints, and none of the live arrows is a loop. This works for every face.
Write $o\in X$ for the toric origin. Each vertex simple $S_j$
has central character $o$. Indeed every positive-length closed
path meets the interior matching $P_p$ just used. Its section
vanishes on $D_p$ by~\eqref{eq:arrow}, and $\pi(D_p)=\{o\}$.
Such paths and $\varepsilon_j$ span the corner at $j$, so evaluation
at $o$ agrees with the action on $S_j$.

\subsection{Comparison at a wall}
If $\eta$ lies in the closure of the chamber of $\sigma$ and on at most one distinct hyperplane $\eta(\one_U)=0$ for proper nonempty $U$, the map to $\eta$-polystable classes has fibres of dimension at most one. In a chamber this is immediate. For an actual wall this follows from \cite[Lemmas 9.1 and 10.5]{IU}. The map to the normalization of the image is an isomorphism (type 0), contracts a curve (type I), or contracts a divisor to a curve (type III). Normalization is finite. We recall that a polystable class records the direct sum of the stable factors. Modules semistable of weight zero form an abelian category of finite length. Indeed the image of a morphism has nonnegative weight as a quotient and nonpositive weight as a submodule, and the kernel and cokernel are then semistable of weight zero as well. Length is bounded by total dimension.

\begin{lemma}\label{lem:det}
Let $M$ be a finite-dimensional $J$-module of dimension vector $d$. Put
\[
 H_M=\{x\in Y:\Hom_J(M,E_x)\ne0\ \text{or}\ \Hom_J(E_x,M)\ne0\}.
\]
If $H_M$ has codimension at least two in $Y$, the acyclic trivialization of
$\det\RHom_J(M,\cR)=L_{-\theta_d}$ extends to a regular section.
\begin{enumerate}
\item If every $E_x$ is $\theta_d$-semistable, this forces $\theta_d=0$.
\item If $\theta_d=0$, then $\RHom_J(M,E_x)=0$ for every $x\notin H_M$. In particular $H_M=\varnothing$ implies $M=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
Use the dimer bimodule resolution \cite[(7.2), Theorems 7.3 and 7.7]{Broom}. Tensoring on the right with $M$ is exact because the augmented resolution splits over the right algebra. In particular $M$ is perfect. Applying $\Hom_J(-,\cR)$ gives a complex $K$ with
\[
 K^0=K^3=\bigoplus_j M_j^*\otimes\cR_j,\qquad
 K^1=\bigoplus_{a:j\to k}M_j^*\otimes\cR_k,\qquad
 K^2=\bigoplus_{a:j\to k}M_k^*\otimes\cR_j.
\]
The sums over arrows include multiplicities. In $\det K=\bigotimes_{l=0}^3(\det K^l)^{(-1)^l}$ the exponent of $\cR_j$ is $-\theta_d(e_j)$. We suppress constant lines. The last fibre cohomology is $\Hom_J(E_x,M)^*$ by Calabi--Yau duality. The whole complex is exact outside $\pi^{-1}(Z_M)$, where $Z_M\subset X$ is the finite support of $M$ over the centre. Indeed a central element annihilating $M$ and invertible on $E_x$ acts in both ways on the same Ext groups.

Off $H_M$ the first map is fibrewise injective and the last surjective. The remaining map $\operatorname{coker} d^0\to\ker d^2$ is between bundles of equal rank. Its determinant is a section of $\det K$, nonzero precisely where the complex is exact. Normality extends it across codimension two. Call the section $s$. When $\theta_d=0$, $s$ descends to a function on $X$ since $\pi_*\OO_Y=\OO_X$. It cannot vanish only on a finite set. This proves the vanishing in part 2. If $H_M$ is empty, \eqref{eq:tilt} then gives $\RHom_Y(\Phi^{-1}M,\OO_x)=0$ at every closed point, so the perfect complex $\Phi^{-1}M$ vanishes by derived Nakayama.

We prove part 1. Call a matching simple if the quiver obtained by removing it is strongly connected. Simple matchings cover the arrows by \cite[Theorem 1.1, (1) implies (8)]{Beil}. On the affine space $V$ with coordinates $t_P$ indexed by all simple matchings put
\[
 F_a=\prod_{P:\,a\in P}t_P.
\]
The complementary paths at each arrow agree as monomials. Where at most one coordinate vanishes the resulting thin module is simple, giving a map to $Y$ on an open $V^\circ$ with complement of codimension at least two. The central characters extend to a morphism $\rho:V\to X$ since the vertex evaluations agree on a dense open. The inverse image of any finite subset of $X$ has codimension at least two. On each coordinate hyperplane a positive-length cycle avoiding the corresponding simple matching gives a nonconstant monomial by coverage. On the coordinate torus the cycle monomials have rank at least two. A face monomial uses every coordinate once, whereas the cycle avoiding a chosen matching uses at least one coordinate and omits the chosen one. Their exponent vectors are independent, so their joint fibres have codimension two.

In the given frames $s$ pulls back on $V^\circ$ to a function, since the common line twist cancels. It extends to a nonzero constant on $V$ by the two codimension bounds. At $0\in V$ all arrows vanish, so $\rho(0)=o$ by the computation for vertex simples. Take $x_0\in\pi^{-1}(o)$. Suppose $\theta_d\ne0$. We construct a monomial $f$ in the arrow sections, nonzero at $x_0$, of weight $-k\theta_d$ for some integer $k>0$. For each arrow $a:j\to l$ nonzero at $x_0$ put $w_a=e_l^*-e_j^*$. If a real vector $h$ satisfies $w_a(h)\ge0$ for these arrows, its upper level sets are submodules. Writing $h$ as a constant plus a nonnegative combination of their indicators gives $-\theta_d(h)\ge0$. Rational cone duality now writes $-k\theta_d=\sum_a n_aw_a$ with $n_a\in\N$. The product with these exponents gives $f$.

Away from $Z_M$, $f/s^k$ descends to a function which extends by normality to $g\in\OO(X)$. Thus $f=(\pi^*g)s^k$ everywhere. On $V$ this is a polynomial identity, with $s$ represented by a nonzero constant. At $0$ all arrows vanish and $f$ has positive degree. Hence $g(o)=0$, contradicting $f(x_0)\ne0$.
\end{proof}

\section{A height obstruction on compact divisors}\label{sec:height}
The determinant argument requires control of a divisor where a thin representation has a prescribed quotient. On a compact divisor, stability tests that quotient against a height function. The same height has a sum of differences that can be computed face by face.

\begin{lemma}\label{lem:height}
Let $E$ be a thin representation whose zero arrows form a perfect matching $P$ with interior lattice point. Let $U\subsetneq Q_0$ have at least two vertices and suppose the full subquiver on $U$ is connected after forgetting directions. If $U$ supports a submodule or a quotient of $E$ of dimension $\one_U$, that module is not $\theta_{\one_U}$-semistable.
\end{lemma}
\begin{proof}
An interior point is a convex combination of all the matching points with all coefficients strictly positive. Indeed subtract a sufficiently small positive fraction of their barycentre and renormalize. Let $P_{\rm av}$ be the same combination of the matching indicators. Every arrow belongs to some matching, so $P_{\rm av}(a)>0$. Equality of the two classes in cellular cohomology gives a real function $h$ on $Q_0$ with
\[
 h(k)-h(j)=P_{\rm av}(a)-P(a)\qquad(a:j\to k).
\]
In particular the height strictly increases on every live arrow, meaning an arrow with nonzero map. Put $h_U(j)=h(j)$ on $U$ and zero elsewhere. On the proposed module the upper level sets in $U$ are submodules. If $\lambda_1<\cdots<\lambda_s$ are the values of $h$ there, then
\[
 h_U=\lambda_1\one_U+\sum_{l=2}^s(\lambda_l-\lambda_{l-1})
 \one_{\{j\in U:\,h(j)\ge\lambda_l\}} .
\]
Semistability would give $\theta_{\one_U}(h_U)\le0$.

On the other hand, the definition of the skew form gives
\begin{equation}\label{eq:face}
 2\theta_{\one_U}(h_U)
 =\sum_{F\in Q_2}\ \sum_{\substack{a:j\to k\ \text{in }F\\j,k\in U}}
             (h(k)-h(j)).
\end{equation}
Every arrow occurs twice. A face contained in $U$ contributes zero by telescoping. A face meeting both parts must have a zero arrow, entering $U$ for a quotient and leaving $U$ for a submodule. This uses up the one matching arrow on the face. Thus every internal arrow of such a face contributes strictly positively. There is at least one such incidence. Otherwise both faces of any internal arrow are contained in $U$. There is an internal arrow by connectivity, and propagating across adjacent faces would put every face in $U$. This contradicts properness.
\end{proof}

\paragraph{Two perturbations.}
Fix a nonconstant dimension vector $d$ and let $\Pi=\operatorname{span}_{\R}\{\delta,d\}$. The integer box $[0,d]$ consists of all integer vectors $u$ with $0\le u_j\le d_j$ for every $j$. Choose a rational $\eta\in\Pi^\perp$ arbitrarily close to $\theta_d$ preserving its nonzero signs on $[0,d]$ and $[0,\delta]$. Require that on these boxes only vectors in $\Pi$ have $\eta$-weight zero. This excludes finitely many proper hyperplanes, since $\theta_d$ annihilates $\Pi$. Choose a rational admissible perturbation $\tau\in d^\perp$ close to $\eta$, with $\tau(\delta)<0$, such that
\begin{equation}\label{eq:center}
 \sigma=\tau-\frac{\tau(\delta)}{|Q_0|}\ell,\qquad
 \ell(u)=\sum_{j\in Q_0}u_j ,
\end{equation}
is generic for thin modules. Both weights preserve nonzero $\eta$-signs on the two boxes. This is possible since centering is an isomorphism $d^\perp\to\delta^\perp$ and $d$ is nonconstant. In particular $E_x$ and any $\tau$-semistable $M$ of dimension $d$ are $\eta$-semistable. They are also $\theta_d$-semistable.

If $d$ has at least three distinct entries, the only nonzero thin subvector in $\Pi$ is $\delta$. Otherwise write
\begin{equation}\label{eq:split}
 d=t\delta+m\one_S,\qquad t\ge0,\quad m\ge1,\qquad T=Q_0\setminus S ,
\end{equation}
where $S$ is the nonempty proper locus of the larger entry. The other possibilities are $\one_S$ and $\one_T$. Hence at most one thin wall passes through $\eta$. We write $\tau(S)=\tau(\one_S)$, and likewise for other weights. Here $\sigma(S)>0$ since $\tau(S)=-(t/m)\tau(\delta)$ and centering adds $-\tau(\delta)|S|/|Q_0|>0$.

\begin{proposition}\label{prop:nonrad}
If $\theta_d\ne0$ and $d$ is supported on at least two vertices, there are no $\tau$-semistable $J$-modules of dimension $d$ for the above perturbation.
\end{proposition}
\begin{proof}
Suppose such an $M$ exists. With slope $\mu_\tau(u)$, $M$ is semistable of slope zero and $E_x$ is stable of negative slope by \eqref{eq:center}. Thus $\Hom_J(M,E_x)=0$. A nonzero image of $E_x\to M$ has $\eta$-weight zero. If it has dimension $\delta$, then $E_x$ embeds in $M$ in the category of $\eta$-semistables. Only finitely many multisets of stable factors are possible, being submultisets of the factors of $M$. The wall fibre bound in Section~\ref{sec:thin} puts these $x$ in a closed set of dimension at most one.

It remains to check \eqref{eq:split}. The image cannot have dimension $\one_T$, since
\[
 \frac{\tau(T)}{|T|}=\frac{(1+t/m)\tau(\delta)}{|T|}
 <\frac{\tau(\delta)}{|Q_0|},
\]
whereas a quotient has slope at least that of $E_x$. For an image of dimension $\one_S$, its $\tau$-weight excludes $t>0$. If $t=0$ then $|S|\ge2$. The image is $\eta$-stable by the choice of $\eta$, so has connected support. It is also $\theta_{\one_S}$-semistable since $\theta_d=m\theta_{\one_S}$ and it is a weight-zero subobject of $M$.

The closed locus $H_M$ lies over the finite set $Z_M$. At a general point of any divisorial component the matching is interior and the only remaining image is the quotient on $S$. Lemma~\ref{lem:height} excludes it. Hence $H_M$ has codimension at least two, contrary to Lemma~\ref{lem:det}(1).
\end{proof}

\section{The walls in the radical}\label{sec:wall}
Suppose $d$ is nonconstant and $\theta_d=0$. Use $\Pi,\eta,\tau,\sigma$ as in Section~\ref{sec:height}. The choice of $\eta$ in $\Pi^\perp$ now has no sign restrictions from $\theta_d$. We may scale it towards zero. In the two-value case we call $\eta$ an actual wall if some $\sigma$-stable thin module is strictly $\eta$-semistable. Such a module has a weight-zero submodule of dimension $\one_T$, since $\sigma(S)>0$. It is unstable for the parameter across the hyperplane. Thus the wall results of \cite{IU} apply.

\begin{lemma}\label{lem:detect}
Let $M$ be $\tau$-semistable of dimension $d$. Every $\eta$-stable factor of $M$ occurs as an $\eta$-stable factor of some $E_x$. Consequently $d$ has the form \eqref{eq:split} and $\eta$ is an actual wall.
\end{lemma}
\begin{proof}
A stable factor $A$ has dimension vector in $\Pi$, hence in the radical. If it occurs in no $E_x$, simplicity in the weight-zero category makes both Hom spaces in Lemma~\ref{lem:det} zero for every $x$. Part 2 of that lemma would give $A=0$. If all $E_x$ were $\eta$-stable, every factor would have dimension $\delta$, contrary to nonconstancy of $d$. A proper thin factor of weight zero requires precisely two distinct entries in $d$.
\end{proof}

\begin{proposition}\label{prop:geometry}
Assume \eqref{eq:split}, $\theta_d=0$, and that $\eta$ is an actual wall. The strictly $\eta$-semistable locus in $Y$ is a divisor $D$ with a toric open neighbourhood
\begin{equation}\label{eq:model}
 D=\PP^1\times\A^1\ \subset\
 U=\Tot_{\PP^1}\OO_{\PP^1}(-2)\times\A^1 ,
\end{equation}
where the inclusion is the zero section times the identity. The projection $D\to\A^1$ is the contraction on $D$. Trivializing a vertex in $S$, the restrictions of $\cR_j$ to $U$ are the pullbacks of $\OO_{\PP^1}$ for $j\in S$ and of $\OO_{\PP^1}(1)$ for $j\in T$.
\end{proposition}

\begin{proof}
Write $Z$ for the strictly semistable locus. Its points have stable submodule and quotient of dimensions $\one_T,\one_S$, respectively. Both supports are connected. Moreover $\theta_{\one_S}=\theta_{\one_T}=0$. If the wall has type 0, every component of $Z$ is a compact divisor by \cite[Lemmas 11.2 and 11.10]{IU}. The locus is torus invariant. At a general point of a component Lemma~\ref{lem:height} applies to a part of cardinality at least two, which exists since $|Q_0|\ge3$. This is impossible. Type II is excluded by \cite[Lemma 10.5]{IU}.

Let $C$ be a torus-invariant complete curve contracted in type I or III. Such a curve is given by an internal edge removed by the toric contraction. For every rational character on the wall the tautological polarization has degree zero on $C$, and it is ample on the chamber side with the sign of \cite{IU}. By \cite[Lemmas 11.21 and 11.30]{IU} the vector
\[
 l=(\deg_C\cR_j)_{j\in Q_0}
\]
therefore belongs to $\Pi$ and is nonconstant. In particular it is radical.

We claim that $H\cdot C=0$ for every compact invariant divisor $H$. Indeed, the complex $\Phi(\OO_H)$ has finite-dimensional cohomology since $H$ is proper. Let $e$ be its alternating dimension vector. Additivity in the calculation of Lemma~\ref{lem:det} gives
\[
 L_{-\theta_e}\simeq
 \det\RHom_J(\Phi(\OO_H),\cR)
 \simeq \det\mathrm{R}\mathcal{H}om_Y(\OO_H,\OO_Y)
 \simeq\OO_Y(-H).
\]
The middle comparison is the dual of the inverse tilting functor. On the vertex projective $J\varepsilon_j$ both sides before taking determinants give $\cR_j$, naturally for path maps. It extends to perfect complexes. The last equality follows by dualizing the divisor sequence. Now $\theta_e(l)=0$, proving the claim.

Lift the two endpoints $p,w$ of the internal edge to height one, and write $u,v$ for the opposite vertices of its adjacent triangles, also at height one. Unimodularity gives
\begin{equation}\label{eq:relation}
 u+v=c p+(2-c)w,\qquad c\in\Z .
\end{equation}
Indeed $p,w,u$ are a lattice basis and the coefficient of $u$ in $v$ is $-1$. The coefficients of $u+v-cp-(2-c)w$ are exactly the intersections of $C$ with the ray divisors. The opposite divisors meet it transversely once, all other divisors apart from the endpoints miss it, and intersecting principal character divisors with $C$ gives the vector relation. Every point with nonzero coefficient must lie on the boundary by the claim.

If $c<0$, the point $w$ lies strictly inside the triangle with vertices $u,v,p$, which is impossible. Interchanging the endpoints excludes $c>2$. If $c=1$, the four points form a unimodular parallelogram, all on the boundary. Transform it to the unit square. For an interior lattice point $b_0$ of $\Delta$, let $a_0$ be the corner obtained by clamping each coordinate of $b_0$ to $[0,1]$. Then $a_0+\epsilon(a_0-b_0)$ lies in the square for small $\epsilon>0$. This makes $a_0$ an interior point of $\Delta$, a contradiction. This step uses the interior lattice point hypothesis.

After interchanging endpoints we thus have $u+v=2p$, with $p$ on a side of $\Delta$. The two triangles exhaust the star of $p$, since the rays from $p$ to $u,v$ are opposite along the boundary. In the basis $p,u-p,w$ the four vectors are
\[
 p=(1,0,0),\quad u=(1,1,0),\quad v=(1,-1,0),\quad w=(0,0,1).
\]
The two affine charts form the product of the resolution of the quadratic cone with a line. Explicitly, in the first two coordinates the base parameters are $t,t^{-1}$ and the fibre parameters transform as $s'=t^2s$. This gives \eqref{eq:model} with $D=D_p$. The third dual coordinate is the primitive inward side normal, so its character is regular on $X$ and separates the affine-line parameters on $D$. Since all the $\PP^1$ fibres are numerically equivalent to $C$, the wall polarization contracts them all. Thus the contraction is of type III, and $Z=D$ by \cite[Proposition 11.31]{IU}.

For clarity, the degree calculation of \cite[Lemma 11.22 and proof of Proposition 11.31]{IU} has the subobject on $T$ in our notation. With a line on $S$ trivialized we have $l=m_C\one_T$ with $m_C$ a positive integer by the chamber sign. By \eqref{eq:arrow} every difference across an arrow is $P_u(a)+P_v(a)-2P_p(a)$. Since $P_u\ne P_v$, some difference has absolute value one. All differences are $0$ or $\pm m_C$, proving the assertion. Finally the two affine charts of $U$ have intersection with units $\C^*t^\Z$, so a line bundle is determined by its fibre degree.
\end{proof}

\begin{proposition}\label{prop:strip}
A nonempty proper $S$ occurs as the positive side $\sigma(S)>0$ of an actual wall with $\theta_{\one_S}=0$ if and only if it is a nonempty proper cyclic interval of strips of a side of $\Delta$. The side and interval are unique. Both parts have at least two vertices.
\end{proposition}
\begin{proof}
We use the boundary matching description in \cite[Propositions 3.5 and 3.6]{HN}. Adjacent corner matchings differ on the disjoint zigzag cycles of the side. On each such cycle a boundary matching selects one alternating half, independently, and off the cycles all side matchings agree. Indeed flipping any subset preserves the matching condition, and the class moves by one primitive step along the side for each flip.

For an actual wall use the side containing $u,p,v$ in \eqref{eq:relation}. The difference $P_u(a)+P_v(a)-2P_p(a)$ vanishes away from its parallel zigzags. Within each strip the undirected graph obtained by retaining the arrows not crossing the zigzags is connected. Join two tile interiors by a path in the strip transverse to edges and avoiding nodes. Thus degrees are constant on each strip. The two connected supports $S,T$ must be complementary intervals since crossing an arrow can only pass to a neighbouring strip.

Conversely let $S$ be such an interval. The arrows between the two parts are precisely the edges dual to its two boundary zigzags. On either side of a boundary zigzag, each edge has exactly one endpoint where the turn follows the incident tile on that side. The two arrows at this turn pair one incoming with one outgoing incidence at the tile. This proves $\theta_{\one_S}=0$, including repeated incidences, as in \cite[Lemma 3.1]{Des}. Each strip contains an internal arrow. The turns of a boundary zigzag alternate, so at some turn the complementary face path lies in the strip, nonempty since the face has length at least three. Both parts therefore contain at least two vertices by looplessness.

On each boundary zigzag of the interval choose the half deleting the arrows from $T$ to $S$. Make either choice on every other parallel zigzag. Put zero maps on the chosen matching and unit maps elsewhere. This is a thin $J$-module since both complementary paths at any arrow evaluate equally. The live internal graphs on $S,T$ are connected without orientations. Indeed inside a strip any deleted common matching edge can be bypassed around an incident face. That dimer node is off all the parallel zigzags, so the bypass stays in the strip and all its edges are live. Between consecutive strips of one part an alternating half of the crossing arrows survives.

Give every live internal arrow in each part a positive rational flow. Define $\eta$ by outgoing minus incoming flow at each vertex using just these arrows. A nonempty proper subset closed under the live arrows of a part has strictly negative weight by connectivity. Thus the submodule on $T$ and quotient on $S$ are both stable at weight zero. The incidence map on each connected graph surjects onto the sum-zero space, as is seen on a spanning tree. The positive flows therefore allow $\eta$ generic in $\Pi^\perp$ for any prescribed finite boxes. The extension is nonsplit since arrows from $S$ to $T$ survive. Its only nonzero proper submodule of weight zero is the one on $T$. Hence a nearby generic $\sigma$ with $\sigma(S)>0$ makes it stable, giving an actual wall.

Finally the unoriented edge set of the cut recovers its two disjoint cycles on the dimer. Each has only one zigzag orientation, since reversing the walk interchanges the two extreme turns at a node of valence at least three. Their oriented homology gives the side, and the specified subset picks the interval.
\end{proof}

\section{The category on the contracted divisor}\label{sec:local}
Keep the hypotheses of Proposition~\ref{prop:geometry}. We first identify a subcategory of $J$-modules by restriction from the open neighbourhood $U$. We then show it contains every semistable module under consideration. Throughout, support on a closed subset means set-theoretic support, allowing arbitrary infinitesimal thickenings.

\begin{lemma}\label{lem:embedding}
Let $B=\C[x,y',z]\rtimes\mu_2$, where the involution negates $x,y'$ and fixes $z$. Consider finite-dimensional left $B$-modules supported over the line $x=y'=0$, that is, annihilated by some power of the ideal generated by $x^2,xy',(y')^2$ in the centre. There is a fully faithful exact functor from these modules to $J$-modules preserving all ambient Ext groups. For dimensions $(a,b)$ in the even and odd spaces, its dimension vector is $a\one_S+b\one_T$. Its image consists of the iterated extensions of the two stable factors of the $E_p$ for $p\in D$, allowing all points of $D$.
\end{lemma}
\begin{proof}
On $U$ write $\OO(j)$ for the pullback of $\OO_{\PP^1}(j)$. The bundle $\OO\oplus\OO(-1)$ is tilting. Indeed for $j=0,1,-1$ the cohomology in degree $l$ of $\OO(j)$ is
\[
 \bigoplus_{h\ge0}H^l(\PP^1,\OO_{\PP^1}(j+2h))\otimes\C[z],
\]
which vanishes for $l>0$. Generation follows by affine projection to $\PP^1$. If the derived Hom from both summands vanishes, the pushforward vanishes by the diagonal resolution
$0\to\OO(-1,-1)\to\OO\to\OO_{\mathrm{diag}}\to0$
on $\PP^1\times\PP^1$. Indeed twisting this resolution by $\OO(-1,1)$ uses the two cohomologies in twists $0,1$ on the second factor. The affine pushforward is conservative. Equivalently these two compact objects generate the derived category of quasi-coherent complexes, and derived Hom identifies the perfect category with that of their endomorphism algebra. For the latter assertion the tensor--Hom adjunction is an isomorphism on the generator, then on its thick closure, and the adjunction counit is detected by the two summands.

Taking $l=0$ identifies the endomorphism algebra of $\OO\oplus\OO(1)$ with $B$. Its two diagonal blocks are even polynomials in $x,y'$ over $\C[z]$, and the two off-diagonal blocks consist of all odd polynomials. The displayed description by homogeneous polynomials gives ordinary multiplication in these blocks, including the product between twists $1$ and $-1$. These are the blocks of the skew group algebra for the idempotents $(1\pm g)/2$, with $g$ the involution. Repeating the summands according to $S,T$ gives the endomorphism algebra of $\cR|_U$, Morita equivalent to $B$ by repeating the respective vector spaces. Use this repetition and restrict along
\[
 J=\End_Y(\cR)\longrightarrow\End_U(\cR|_U).
\]
This defines the stated exact functor, also for families.

Here is why this restriction preserves Ext. Under the local version of \eqref{eq:tilt}, with the dual bundle, the two simple modules at a scalar $z=\lambda$ correspond to
\begin{equation}\label{eq:simples}
 \OO_{C_\lambda}(-2)[1]\quad\text{and}\quad
 \OO_{C_\lambda}(-1),\qquad C_\lambda=\PP^1\times\{\lambda\}\subset D ,
\end{equation}
in that order. Tensoring by $\OO,\OO(1)$ and taking cohomology gives the two vertex spaces, and the line coordinate acts by $\lambda$. These exhaust the simples with this support since $x,y'$ generate a nilpotent ideal after factoring out a power of the central ideal. The two complexes in~\eqref{eq:simples} are perfect since $U$ is smooth. Their images are therefore perfect $B$-modules. By induction on length every finite module with the prescribed support is perfect and its inverse image is supported on finitely many complete fibres. Such complexes extend by zero to perfect complexes on $Y$. The fibres are already closed in $Y$, so the extension is zero in a neighbourhood of the complement of $U$. This extension is fully faithful by restriction. Applying \eqref{eq:tilt} to it gives precisely the restriction functor above, since derived sections against the global bundle are computed on $U$ with the restricted path maps. This proves the Ext assertion, including compatibility with extension classes.

For $p\in C_\lambda$ the sequence
$0\to\OO_{C_\lambda}(-2)\to\OO_{C_\lambda}(-1)\to\OO_p\to0$
gives, after rotation and applying $\Phi$, a submodule on $T$ with quotient on $S$. These are the stable factors at the wall. Conversely all extensions between images come from extensions on $U$ by the $\Ext^1$ isomorphism. This proves the description of the image.
\end{proof}

\begin{lemma}\label{lem:transport}
For $d=t\delta+m\one_S$ as in \eqref{eq:split}, $\tau$-semistability is equivalent under Lemma~\ref{lem:embedding} to semistability for the weight
\[
 (a,b)\longmapsto t a-(t+m)b
\]
on the two spaces, and all $\tau$-semistable $J$-modules of dimension $d$ occur this way.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:detect} the only other possible $\eta$-stable factors are $E_p$ for $p\notin D$. Their inverse images are point sheaves disjoint from the supports in \eqref{eq:simples}. All Ext groups between the two groups of factors vanish in both directions. Induction on length thus splits off the factors outside $D$ as a direct summand. Such a nonzero summand has strictly negative $\tau$-weight since $\tau(\delta)<0$, and its complement would destabilize. Hence the entire module is in the image.

Every object built from the two wall factors is $\eta$-semistable. Submodules of strictly negative $\eta$-weight remain negative at $\tau$. A submodule of weight zero and its quotient have factors from the same list, so the inclusion comes from a submodule on the local side by full faithfulness and exactness. Conversely every local submodule gives one of weight zero at $\eta$. The induced weight is $(\tau(S),\tau(T))=(-\tau(\delta)/m)(t,-t-m)$ by \eqref{eq:split}, with positive prefactor. This includes $t=0$.
\end{proof}

\begin{proposition}\label{prop:matrix}
With the same hypotheses the semistable $J$-module locus is empty unless $m$ divides $t$. If $t=mn$, $n\in\N$, there is an isomorphism of algebraic stacks
\begin{equation}\label{eq:stack}
 [\Crit(f_d|_{V_d^{\tau\text{-}\ssm}})/G_d]
 \simeq [\Mat_m(\C)/\GL_m(\C)]
\end{equation}
where the action on the right is conjugation. In particular the critical scheme is smooth of dimension $\dim G_d$.
\end{proposition}
\begin{proof}
Write $V_+,V_-$ for the two spaces, and let $A,B_1:V_+\to V_-$ and $C_1,D_1:V_-\to V_+$ be the respective directions of $x,y'$. First consider a stable factor. Its dimensions $(a,b)$ are proportional to $(t+m,t)$, hence $a>b$. The central $z$ acts by a scalar, and $x^2,xy',(y')^2$ act by zero by Schur's lemma and the support condition. If $t>0$, the common kernel of $A,B_1$ must vanish by the positive weight at $+$. The reverse maps have image in this kernel, so they vanish. At $t=0$ the negative space is zero and stability just gives the positive simple.

For $t>0$ the remaining pair is a stable representation of the two-arrow Kronecker quiver. Its endomorphisms are scalars, so the differential of its change-of-bases orbit has rank $a^2+b^2-1\le 2ab$. Thus $a-b=1$, and the orbit is open. Proportionality forces $t/m=b=n$ to be integral. There is only one such orbit since the space of pairs is irreducible.

For existence let $P_n$ be the pair of projections from $\C^{n+1}$ to $\C^n$ deleting the last and the first coordinate respectively. For any proper nonzero subspace $L\subset\C^{n+1}$ one has $\dim(AL+B_1L)\ge\dim L$. Otherwise both kernels lie in $L$ and the images are equal. Write $v_1,\ldots,v_{n+1}$ for the basis of the source. Then $v_1\in L$. If $v_j\in L$ with $j\le n$, then $B_1v_{j+1}=Av_j\in B_1L$ and $\ker B_1\subseteq L$ give $v_{j+1}\in L$. This contradicts properness. For a subrepresentation with positive space $L$, the inequality gives strictly negative weight $n\dim L-(n+1)\dim V'_-$ when $L$ is nonzero and proper. The zero and full positive spaces give the remaining cases directly. Thus $P_n$ is stable, with $P_0$ the positive simple.

For any semistable module the forward pair is $P_n^{\oplus m}$. Indeed it has a filtration by $P_n$, and the surjective orbit differential for $P_n$ says precisely that any off-diagonal pair defining a self-extension can be removed by changing splittings. The same differential for $P_n^{\oplus m}$ is surjective block by block. For endomorphisms $X_+,X_-$ the differential and its trace dual satisfy
\[
 \begin{aligned}
 D(X_+,X_-)&=(X_- A-A X_+,\,X_-B_1-B_1 X_+),\\
 D^*(-D_1,C_1)&=(D_1 A-C_1 B_1,\, B_1 C_1-A D_1).
 \end{aligned}
\]
Commutativity of $x,y'$ sets both entries of the second line to zero. Since $D$ is onto, $C_1=D_1=0$. The coordinate $z$ is an arbitrary endomorphism of the forward pair, that is, an $m$ by $m$ matrix. Conversely every such matrix gives a semistable object by triangularizing it and taking the resulting filtration. The automorphism group of the fixed pair is $\GL_m$.

We justify the scheme structure in \eqref{eq:stack}. In the local representation scheme the forward pair lies in the open orbit just described. Over that orbit the transpose differential is a split injection locally, forcing the two reverse maps to vanish scheme-theoretically. The commuting $z$ then ranges over the endomorphism bundle. This gives the right-hand stack and an algebraic morphism to the left by restriction. It is bijective on isomorphism classes over $\C$ and induces isomorphisms on automorphisms and first-order deformations by Lemma~\ref{lem:embedding}. Indeed first-order deformations with marked special fibre are self-extensions, and every self-extension still has the prescribed set-theoretic support. The semistable condition is open.

For more detail, pull back by the atlas of framed representations on the left, namely the critical scheme itself. The source becomes the frame bundle modulo $\GL_m$ of the repeated representation on the right, a smooth algebraic space of dimension $\dim G_d$ since the matrix space and $\GL_m$ have equal dimension and the action on frames is free. The resulting morphism is of finite type, bijective on complex points, and induces tangent isomorphisms. Indeed, forgetting frames has kernel the infinitesimal base changes modulo infinitesimal automorphisms on both sides. At every closed point the target has local dimension at least that of the source, $\dim G_d$, by the dimension inequality for a quasi-finite map and at most this dimension by the tangent bound. It is therefore regular, even without first taking its reduction. The morphism is \'etale by the tangent criterion. The complement of the image and the complement of the diagonal in the fibre product are constructible with no complex points. Both are empty, so the morphism is surjective and universally injective, hence an isomorphism. Descent proves \eqref{eq:stack}.
\end{proof}

\section{Vanishing cycles and the spectrum}\label{sec:count}
We first relate the stack normalization to the ray identity.
Let $V=V_d^{\theta\text{-}\ssm}$ and take free approximations
$U_i\subset E_i$ of $G_d$ in representations $E_i$, with
$\operatorname{codim}(E_i\setminus U_i)\to\infty$. The principal
$G_d$-bundle $V\times U_i\to V\times^{G_d}U_i$ is Zariski locally
trivial. By smooth pullback for vanishing cycles, additivity and
the compact-support correction of~\cite[Section 2.2]{DM}, the
normalized class at this stage is
\[
 \LL^{\chi(d)/2}
 \frac{[H_c^\bullet(V,\ph_{f_d}\Q)]}{[G_d]}
 [U_i]\LL^{-\dim E_i}.
\]
The factor $[U_i]\LL^{-\dim E_i}$ tends to one in the weight completion,
so $A_\theta(d)=[\cH_\theta(d)^\vee]$. For admissible $\tau$ the
dual of the integrality formula~\cite[(62)]{DM} gives
\[
 \Omega_*(d)=[H_c^\bullet(\cM_\tau(d),\cB_\tau(d))].
\]
Indeed the class of the dual virtual classifying space factor is
$\sum_{j\ge0}\LL^{-j-1/2}=(\LL^{1/2}-\LL^{-1/2})^{-1}$
in~\eqref{eq:ray}. We use this comparison only after the generic
perturbation on the finite box described there.
\begin{lemma}\label{lem:cycles}
In the situation of \eqref{eq:stack} the stack coefficient is
\[
 A_\tau(d)=\frac{\LL^{m^2}}{[\GL_m]} .
\]
\end{lemma}
\begin{proof}
Put $V=V_d^{\tau\text{-}\ssm}$ and $Z=\Crit(f_d|_V)$. A matching gives a grading of weight one on $W$ by scaling its arrows, so Euler's identity makes $f_d$ zero on $Z$. Proposition~\ref{prop:matrix} gives smoothness of $Z$ as a scheme. The tangent kernel of the Hessian is the tangent space of the critical scheme, hence the normal quadratic form is nondegenerate of rank $c=\dim V_d-\dim G_d$.

For a smooth critical locus the unnormalized vanishing cycles are the constant object on it with the quadratic factor $\LL^{c/2}$ and the sign local system of the normal Hessian. This is the stabilization isomorphism of \cite[Theorems 5.1 and 5.4, Example 5.5]{BBDJS} applied to $Z\hookrightarrow V$, with the monodromic convention of \cite[Section 2.2, Example 2.4]{Dav}. Locally the transverse function is a sum of $c$ squares, each contributing $\LL^{1/2}$, and changes of orthogonal frames act through the determinant. The orientation double cover is $G_d$-equivariant since the normal quadratic form is invariant. It is trivial on the stack in \eqref{eq:stack}. Its pullback to the affine matrix space is trivial and the connected group $\GL_m$ cannot exchange the sheets. In particular it is trivial on $Z$.

The power of $\LL$ in \eqref{eq:virtual} cancels the transverse factor. Finally $[Z]/[G_d]=[\Mat_m]/[\GL_m]$ by the stack isomorphism, or by taking the common frame space and using Zariski local triviality of the two general linear group torsors.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
On a vertex ray the coefficient is $\LL^{m^2/2}/[\GL_m]$, since $V_{me_j}$ is a point. Equivalently, the stable moduli space for $e_j$ is a point with zero function, and for $me_j$, $m>1$, no stable quiver representation exists. The BPS sheaf definition of \cite[(2.5)--(2.6)]{Des} and integrality \cite[Theorem A]{DM} give $\Omega_*(e_j)=1$ and zero on subsequent multiples. This is the quantum dilogarithm of \cite[Example 2.7]{MP}. On the diagonal \cite[Proposition 3.5(i), (3.11)]{Des} applies to this toric quiver with potential, giving the second line of the formula. There is no chamber choice on the diagonal at the level of the invariant since $\delta$ is radical.

On a nonradical ray other than a vertex ray, Proposition~\ref{prop:nonrad} gives empty semistable critical loci in every positive degree, with the perturbation chosen in that degree. Thus all the coefficients and invariants vanish by perturbation independence and \eqref{eq:ray}.

Consider a nonconstant radical ray. By Lemma~\ref{lem:detect} a nonempty locus requires two values as in \eqref{eq:split} and an actual wall, hence by Proposition~\ref{prop:strip} a strip interval $S$. Moreover Proposition~\ref{prop:matrix} requires $m\mid t$. Consequently the only possible primitive vectors are
\[
 v=n\delta+\one_S,\qquad n\in\N.
\]
For each such interval the converse in Proposition~\ref{prop:strip} supplies the wall. For every upper multiplicity $h$ choose $\eta$ in its open set avoiding the finitely many extra hyperplanes for $hv$. In \eqref{eq:center} the adjacent weight has $\sigma(S)>0$, so the exhibited extension stays stable. The same weights work at all multiplicities through $h$. Lemma~\ref{lem:cycles} gives the series
\[
 F(s)=1+\sum_{m\ge1}\frac{s^m}{\prod_{j=1}^m(1-\LL^{-j})}
 =\Exp\left(\frac{s}{1-\LL^{-1}}\right).
\]
Indeed $(1-s)F(s)=F(\LL^{-1}s)$, which uniquely fixes the coefficients, and the exponential satisfies the same identity because $\Exp(s)=(1-s)^{-1}$ and $\LL^{-1}$ is a line class. Since $\LL^{1/2}/(\LL^{1/2}-\LL^{-1/2})=1/(1-\LL^{-1})$, the ray formula gives $\Omega_*(v)=\LL^{1/2}$ and $\Omega_*(mv)=0$ for $m>1$. Disjointness and uniqueness follow from Proposition~\ref{prop:strip}.
\end{proof}

\paragraph{The cyclic triangle.}
We finish the verification in Example~\ref{ex:cyclic} directly from matching classes. More generally take three steps $a,b',-a-b'$ generating $\Z/N\Z$, with period lattice
$K=\{(s,t)\in\Z^2:as+b't\equiv0\bmod N\}$. The three constant matchings on the grid select the horizontal, vertical or negative diagonal arrows. Relative to the last, their cohomology classes are the restrictions to $K$ of the two coordinate forms and zero. These give the whole polygon. Translating any matching over all $N$ vertices and averaging preserves its cohomology class relative to the last matching, since translations act trivially on torus cohomology. The result is constant in each direction with nonnegative entries summing to one.

In the lattice $K^*=\Hom(K,\Z)$ the triangle therefore has area $N/2$, since $[\Z^2:K]=N$. The lattice lengths of its edges are the divisibilities of $s,t,s-t$ as forms on $K$. For $(a,b')=(1,2)$ these are $\gcd(N,2),1,\gcd(N,3)$. Substitute $s=Nj-2t$ with $j,t\in\Z$. Under the stated coprimality condition all three lengths are one, so Pick's formula gives $(N-1)/2$ interior points. This also explains why divisibility by two or three changes the off-diagonal question.

\section{Purity at general stability}\label{sec:pure}

Products of stack classes can mix radical and nonradical degrees.
In the logarithm, different slopes interact only through brackets.
Centrality then removes every radical input from these interactions. For comparison, Davison and Mandel
prove the corresponding purity and parity statements for zero potential
\cite[Propositions 6.21--6.22]{DMan}. For a use of cohomological wall crossing
in a McKay setting see \cite[Section 4.6]{DOS}.

\begin{proof}[Proof of Corollary~\ref{cor:pure}]
Put $|a|=\sum_j a_j$. For a real weight $\lambda$ recall the slope
$\mu_\lambda(a)=\lambda(a)/|a|$, corresponding to the central charges
$-\lambda_j+\sqrt{-1}$ of \cite[Section 3.1]{DM}. We first work with
weights for which equal slopes imply proportional dimension vectors.
Every $d$-general weight can be perturbed in $d^\perp$ to such a weight
without changing the signs on the finite box $[0,d]$. Indeed we can avoid
the countably many hyperplanes defined by integral vectors outside $\Q d$.
Then $|b|a-|a|b$ has weight zero for equal slopes, so it belongs to
$\Q d$ and has coordinate sum zero, hence vanishes. Preserving the signs
preserves the semistable open, its stable locus and the good quotient in
degree $d$, as well as the descended function.

\paragraph{Graded coefficients.}
Let $S_\lambda(a)$ denote the dual of the compactly supported cohomology
of the stack of $\mu_\lambda$-semistable quiver representations of dimension
$a$ with coefficients in the monodromic vanishing cycles of its normalized
intersection complex. We use the full category of representations.
Let $S(a)$ denote the same object without a stability condition.
The matching action gives the trace function weight one, so that its
critical values are zero, also on the smooth approximations used for
equivariant cohomology \cite[Assumption 2.14 and Section 2.2]{DM}.

For $E$ bounded below and finite in each degree record
\begin{equation*}
 P(E)=\sum_k [E^k]_{\oplus}t^k,\qquad
 \xi=P(\LL^{1/2})=[\mathsf T]_\oplus t,\qquad
 P(E)\in K_0^{\oplus}(\mathrm{MMHS})_{\Q}((t)).
\end{equation*}
Here $\mathrm{MMHS}$ denotes finite-dimensional monodromic mixed Hodge
structures. The split group imposes only direct sum relations. Each stack
coefficient is bounded below and finite in every degree in this dual
convention \cite[Theorem 4.10 and Corollary 4.13]{DM}. Tensor products
multiply these series. The category has finite length by the faithful
exact forgetful functor \cite[Remark 2.10 and (28)]{DM}, so Krull--Schmidt
makes the split group free on indecomposables. Each power of the half-Tate object is invertible and hence indecomposable. Consequently, if
$P(E)$ is a Laurent series in $\xi$ with rational
coefficients, then $E^k$ is a sum of copies of the
degree-$k$ component of $\LL^{k/2}$. This detects actual summands even
after tensoring the split group with $\Q$.

\paragraph{Comparison of ordered products.}
Complete in total dimension and put $x^a x^b=\xi^{\langle b,a\rangle}x^{a+b}$.
By \cite[Corollary 4.13 and (51)]{DM} we have
\begin{equation}\label{eq:gradedwall}
 1+\sum_{a\ne0}P(S(a))x^a
 =\prod_{\mu\ \mathrm{decreasing}}
  \left(1+\sum_{\mu_\lambda(a)=\mu}P(S_\lambda(a))x^a\right).
\end{equation}
Only finitely many slopes occur in any truncation. The order and the
twist use dual compact supports. In particular
$\langle a,b\rangle=\chi_Q(a,b)-\chi_Q(b,a)$ in our convention.

We prove by induction on $|d|$ that for every weight separating the rays
as above and every $d\notin R$,
\begin{equation}\label{eq:stackpure}
 P(S_\lambda(d))\in \xi^{\chi_Q(d,d)}\Q((\xi^2)).
\end{equation}
For $d=me_j$ the absence of loops gives
$S_\lambda(d)=\LL^{m^2/2}\otimes H(B\GL_m,\Q)$, which has the required
form by the Chern class description of $H(B\GL_m,\Q)$.

For any other such $d$, choose a second weight $\lambda_0$ by perturbing
the weight of Proposition~\ref{prop:nonrad} in $d^\perp$ as above.
The semistable critical locus in degree $d$ is empty, so
$S_{\lambda_0}(d)=0$ by support of vanishing cycles.
Compare the coefficient of $x^d$ in the ordinary logarithm of
\eqref{eq:gradedwall} for $\lambda$ and $\lambda_0$.
The Baker--Campbell--Hausdorff formula gives a sum of the logarithms
of the individual factors and iterated brackets of length at least two.
For $\lambda$ the linear sum contributes $P(S_\lambda(d))$ and products of coefficients
of smaller dimensions on the ray of $d$, all outside $R$. In a bracket
every input has smaller total dimension. A homogeneous input of degree
in $R$ is central and kills the bracket. Every remaining input comes
from a single ray outside $R$, so expanding its logarithm still uses only
smaller nonradical degrees. The same description holds for $\lambda_0$.

All these lower terms have the parity required in \eqref{eq:stackpure},
since the twist preserves it by
\begin{equation*}
 \chi_Q(a+b,a+b)\equiv
 \chi_Q(a,a)+\chi_Q(b,b)+\langle b,a\rangle\pmod 2.
\end{equation*}
They are Laurent series in $\xi$ by induction. Subtraction now proves
\eqref{eq:stackpure}, without using a class in any radical degree.

\paragraph{Passing to BPS cohomology.}
Take $\lambda$ to be the perturbation of $\theta$ chosen at the outset.
The slope of $d$ is generic in the sense of \cite[Definition 3.1]{DM}.
By cohomological integrality \cite[Theorem 4.10, (62)]{DM}, the part
of symmetric degree one in dimension $d$ is a direct summand
\begin{equation*}
 H(B\C^*,\Q)_{\mathrm{vir}}\otimes\mathrm{BPS}_\theta(d)
 \ \subseteq\ S_\lambda(d),\qquad
 H(B\C^*,\Q)_{\mathrm{vir}}=\bigoplus_{j\ge0}\LL^{j+1/2}.
\end{equation*}
Here Verdier self-duality identifies the dual of compactly supported BPS
cohomology with ordinary BPS cohomology \cite[Remarks 4.7--4.8]{DM}.
Taking $j=0$ shifts the degree by one. The split coefficient criterion
and \eqref{eq:stackpure} therefore give the asserted half-Tate type and
parity, including for nonprimitive $d$. Duality negates both degree and
weight, giving the compactly supported assertion.
\end{proof}

\paragraph{Numerical invariants and scattering diagrams.}
In the notation of \cite[(1.1)--(1.5)]{AB}, $\omega_Q(d,u)=\theta_d(u)$.
When the stable locus is nonempty the GIT quotient has dimension
$1-\chi_Q(d,d)$, so undoing the normalization in Corollary~\ref{cor:pure}
gives $\Omega^{+,\theta}_d=\sum_k b_k\ge0$ outside $R$. Both sides vanish
when the stable locus is empty. Outside $R$, for $d$ supported on at least
two vertices, the weight of Proposition~\ref{prop:nonrad} can be moved
arbitrarily close to $\theta_d$ by \eqref{eq:perturb} without changing
the semistable open. The direct summand then gives zero at the attractor.
On a vertex ray only $e_j$ has a stable representation, contributing one.
This verifies \cite[Definition 1.4]{AB}. In addition to numerical
nonnegativity, \cite[Theorems 1.8 and 1.20]{AB} thus give the equivalence
of the stability scattering diagram after removal of its central walls
with the cluster scattering diagram of $Q$.

\section{Pairs of arrows and vanishing cycles}\label{sec:pairs}

The following comparison will allow us to eliminate pairs of matrices
before computing the BPS sheaf. Even when the potential splits on the
representation space, the quotient need not be a product. We recover
its intersection complex from one perverse degree of a projective
morphism.

\subsection{The lowest perverse degree}
Let $D$ be a symmetric quiver, so each pair of distinct vertices has
the same number of arrows in either direction. Use zero stability.
Let $\mathbf m$ be a nonzero dimension vector admitting a simple
representation, and let $M$ be the affine quotient by changes of bases.
At each vertex $i$ choose $f_i>0$ labelled vectors. A framed representation
is cyclic if these vectors generate it under the arrows of $D$. Let
$C$ be the moduli space of cyclic representations, with the framing
source fixed, and $\rho:C\to M$ the map forgetting the vectors and
taking semisimplification. Write
\[
 L=\sum_i f_i m_i,\qquad t=L-1,\qquad \mathsf T=\LL^{1/2}[1].
\]
Thus $\mathsf T$ lies in degree zero. We use $\pH^k$ for perverse cohomology.

\begin{lemma}\label{lem:lowest}
The complex $R\rho_*\vic_C$ has no perverse cohomology below $-t$, and
\[
 \pH^{-t} R\rho_*\vic_C\cong \vic_M\otimes\mathsf T^{-t}.
\]
\end{lemma}
\begin{proof}
The simple locus is dense. Over it $\rho$ is an \'etale locally trivial
$\PP^t$-bundle, since the only automorphisms are scalars. The space $C$
is smooth of dimension $b_0+t$, where $b_0=\dim M$. Symmetry makes
zero stability generic in the sense of~\cite[Section 2]{MR}. By
\cite[Theorem 2.2]{MR} the map is projective and admits a stratification
with
\[
 2\dim\rho^{-1}(x)\le 2t+\operatorname{codim}_M S,\qquad x\in S,
\]
strictly off the simple stratum. If a simple constituent of
$\pH^k R\rho_*\IC_C$ has support $Z$, the decomposition theorem~\cite[Section 4.5]{SaM} and
proper base change at a general point $x\in Z$ give
\[
 b_0+t+k-\dim Z\le 2\dim\rho^{-1}(x).
\]
Indeed the constituent contributes a nonzero stalk in degree $k-\dim Z$
of $R\rho_*\IC_C$. The stratum through a general $x$ has dimension at least
$\dim Z$. Thus $k\le t$. Over the simple locus the direct image
is locally constant up to shifts, so a constituent of proper support
misses that locus and the strict fibre bound gives $k<t$.
Duality gives the lower bound. The unique contribution in degree $-t$
is the intermediate extension of the constant $H^0(\PP^t,\Q)$ on
the simple locus. Normalizing gives the displayed twist.
\end{proof}

\subsection{Deleting pairs}
Let $D_0$ be obtained by deleting pairs of opposite arrows, allowing
also pairs of loops. Use subscripts $0$ for the corresponding spaces
and maps with the same multiplicities and framing. In the representation
space, write $z$ for the old variables and $u,v$ for the two halves of
the deleted pairs. Use the sum of trace pairings to identify their
spaces with duals. Let $G_0$ be any invariant polynomial in $z$ and put
\[
 G=G_0(z)+\langle u,v\rangle_{\rm tr}.
\]
Bars denote functions on affine quotients. Setting $u=v=0$ induces
a closed immersion $j:M_0\to M$, since forgetting the pairs is a retraction.

\begin{lemma}\label{lem:delete}
Assume that $D$ has a simple representation of dimension $\mathbf m$.
\begin{enumerate}
\item If $D_0$ does as well, then
$\ph_{\bar G}\vic_M\cong j_*\ph_{\bar G_0}\vic_{M_0}$.
\item Suppose $D_0$ is the disjoint union of two quivers, each admitting
a simple representation of its prescribed nonzero dimension. Then
$\ph_{\bar G}\vic_M=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
On the smooth space of cyclic representations, the derivatives in
the new arrow directions force $u=v=0$ at a critical point. We can
take these derivatives on the open set of framed matrices before
the free change-of-bases action. Thus the vanishing cycles on $C$ are
supported on the closed copy of $C_0$.

The open set on which the old arrows alone suffice to generate the
representation from the framing is the total space over $C_0$ of
$E\oplus E\dual$, where $E$ is the sum of the new forward Hom bundles.
The function on this open set is the old function plus evaluation.
For $h=\rk E$, the transverse vanishing cycle contributes $\LL^h$,
cancelled by the change $\LL^{-h}$ in the virtual normalization.
The transition matrices act on the quadratic space by $g\oplus(g^{-1})^t$
and have determinant one. Thus there is no sign local system. This is
the hyperbolic case of stabilization~\cite[Theorems 5.1 and 5.4]{BBDJS}
with the monodromic Thom--Sebastiani convention of
\cite[Proposition 2.13]{DM}. Since evaluation has only zero as a critical
value, the comparison at value zero uses only the zero fibre of $G_0$.

Extending from the zero section and using commutation with proper
direct images gives
\[
 \ph_{\bar G} R\rho_*\vic_C
 \cong j_* \ph_{\bar G_0} R\rho_{0,*}\vic_{C_0}.
\]
Take perverse degree $1-L$. In the first case
Lemma~\ref{lem:lowest} and perverse exactness of monodromic vanishing
cycles give the assertion after cancelling $\mathsf T^{1-L}$. In the second
case the framed space and its map are products. If $L_A,L_B$ are the
two framing dimensions, the lowest perverse degree on the right
before vanishing cycles is
\[
 (1-L_A)+(1-L_B)=2-L.
\]
Closed pushforward and vanishing cycles are perverse exact. Hence
the right hand side contributes nothing in degree $1-L$.
\end{proof}

\section{The diagonal BPS sheaf}\label{sec:diag}

Fix $n\ge1$ and a thin generic weight $\sigma$. Use a single rational
representative preserving signs and zeros on $[0,n\delta]$. This
preserves the semistable opens and direct sum maps through $n\delta$,
even if $\sigma$ lies on a wall for $n\delta$. Write $Y=Y_\sigma$.
A point of the GIT quotient records a polystable representation.
We first locate the possible support of the sheaf, then determine it
on open sets where a spanning tree of arrows can be made into identity
matrices.

\subsection{Slices at polystable representations}
Let $P$ be a polystable $Q$-representation of dimension $d$ for a
weight $\theta\in d^\perp$, and let $H=\operatorname{Aut}_Q(P)$.
Its stable factors are simple in the abelian category of semistables
of weight zero, so $H$ is a product of general linear groups.
Take an $H$-invariant linear complement $N$ to the tangent space of the
orbit in $V_d$. In an affine saturated GIT neighbourhood of $P$, the map
\[
 G_d\times^H(P+N)\longrightarrow V_d,\qquad [g,P+z]\longmapsto g(P+z)
\]
is understood on the inverse image of the neighbourhood. Its differential
at $[1,P]$ is an isomorphism. One may intersect the slice with an
$H$-invariant affine principal open containing $P$ inside this
neighbourhood. The induced map of quotient stacks is representable
since $H\subset G_d$, and it preserves the stabilizer at $P$. Both
points are closed in their moduli fibres. Luna's fundamental lemma
in the form of~\cite[Theorem 3.14]{AHR} therefore gives an \'etale map
on good moduli spaces near the designated point. In particular we can
compute IC vanishing cycles on the germ of $N/\!/H$ at zero, using
$F(z)=f_d(P+z)$. We use the same lemma for $H$-equivariant changes of
coordinates fixing zero with invertible differential.

\begin{lemma}\label{lem:polysupport}
For every $\theta$ the support of $\cB_\theta(d)$ consists only of
classes of polystable $J$-modules. For $\theta=\sigma$ and $d=n\delta$,
each such module is of the form
\begin{equation}\label{eq:polysum}
 P=\bigoplus_{\nu=1}^s E_{x_\nu}^{\oplus m_\nu},
 \qquad x_\nu\in Y\ \text{distinct},\quad m_\nu>0,\quad
 \sum_{\nu=1}^s m_\nu=n .
\end{equation}
\end{lemma}
\begin{proof}
If $P$ does not satisfy the Jacobi relations, the differential of the
trace is nonzero and vanishes along the orbit. Hence $dF_0$ on $N$ is
a nonzero invariant covector. Split off a trivial line complementary
to its kernel and replace its coordinate by $F-F(0)$. This change is
\'etale at zero. On the quotient the function becomes a projection
from a product with a line, up to translation. Its IC vanishing cycles
are zero by the external product formula for IC and Thom--Sebastiani,
since a translated line coordinate has zero vanishing cycles.

For a polystable $J$-module of dimension $n\delta$, remove all stable
factors isomorphic to some $E_x$, and let $M$ be the sum of the remaining
factors. The dimension of $M$ is a multiple of $\delta$. Both Hom spaces
between $M$ and each $E_x$ vanish by stability. Lemma~\ref{lem:det}(2)
gives $M=0$. This argument only uses the dimension of the sum of the
remaining factors.
\end{proof}

\begin{lemma}\label{lem:mixed}
At every point of~\eqref{eq:polysum} with $s\ge2$, the stalk of
$\cB_\sigma(n\delta)$ vanishes.
\end{lemma}
\begin{proof}
Choose the complement block by block. The cokernel of the infinitesimal
change-of-bases map for the quiver without relations identifies it with
\[
 N=\bigoplus_{\nu,\mu}
 \Ext^1_Q(E_{x_\nu},E_{x_\mu})\otimes
 \Hom(\C^{m_\nu},\C^{m_\mu}),\qquad
 H=\prod_\nu\GL_{m_\nu}(\C).
\]
Compare the local quiver description for acyclic quivers in
\cite[Theorem 4.1]{ALB}. The slice argument above allows oriented cycles.
By the ordinary Euler form and the Hom spaces of stable objects,
each ordered pair of distinct vertices has $r=-\chi(\delta)$ arrows
and each vertex has $r+1$ loops. Here $r=|Q_1|-|Q_0|$ is the number
of nodes of the dimer by the torus Euler formula, so $r\ge2$.
The local quiver and every nonempty full subquiver have simple
representations with the given multiplicities. At each vertex take
two loops generating the full matrix algebra, for instance a diagonal
matrix with distinct entries and a cyclic permutation. Between any
two distinct vertices take a nonzero map in each direction.

Partition the points into two nonempty sets $A,B$. Denote the internal
coordinates by $z$ and the coordinates from $A$ to $B$ and back by
$u,v$, respectively. At $P$ the kernel of the Hessian on $V_{n\delta}$
is the tangent space to the Jacobi representation scheme, since
its equations are the first derivatives. Dividing by tangent vectors
to the orbit identifies the kernel on $N$ with $\Ext^1_J(P,P)$ by
the description of first-order module deformations. By~\eqref{eq:tilt},
$\Ext^1_J(E_x,E_y)=0$ for $x\ne y$, since the two skyscraper sheaves
have disjoint supports. Thus the kernel has no cross terms.

The scalar acting on one group of vertices gives opposite weights to
$u$ and $v$ and fixes $z$. The Hessian consequently pairs the two
cross spaces perfectly. Write the polynomial on the slice as
\[
 F=F_0(z)+\sum_{a\ge1} F_a(z,u,v),\qquad
 \deg_{u,v}F_a=(a,a),\qquad
 w=\sum_{a\ge1}\frac1a\,\partial_u F_a .
\]
Identify the dual of the $u$-space with the reverse arrow space by
choosing dual bases of arrow labels and using the trace. Euler's
identity gives $F=F_0+\langle u,w\rangle_{\rm tr}$. The polynomial map
$(z,u,v)\mapsto(z,u,w)$ is $H$-equivariant and fixes zero. Its
differential is invertible there because $D_vw(0)$ is the cross
Hessian. The resulting map on quotients is \'etale at zero by the
slice argument above. Apply Lemma~\ref{lem:delete}(2) to the new
polynomial on the full local quiver. Removing the pairs leaves exactly
the two disjoint full subquivers. This proves the vanishing, since
intersection complexes and vanishing cycles pull back under \'etale maps.
\end{proof}

\subsection{A chart at a torus fixed point}
Fix a torus fixed point $p\in Y$. Call an arrow live if it is nonzero
on $E_p$. Let $U_p\subset V_{n\delta}$ be the open set where all live
arrows are invertible. Its live graph is connected when orientations
are forgotten, since $E_p$ is indecomposable.

\begin{lemma}\label{lem:saturated}
The open set $U_p$ is contained in the semistable locus and is saturated
there for the good quotient.
\end{lemma}
\begin{proof}
For a subrepresentation with dimension vector $a$, the entries $a_j$
are nondecreasing along every live arrow. Each superlevel set
$S_h=\{j:a_j\ge h\}$ supports a subrepresentation of $E_p$. Hence
\[
 \sigma(a)=\sum_{h=1}^n\sigma(\one_{S_h})\le0 .
\]
Equality forces every nonempty $S_h$ to be the whole vertex set, so
the $a_j$ are constant. In this case each live arrow induces isomorphisms
on the subrepresentation and the quotient. Conversely, invertibility
on both terms implies invertibility on the extension. Membership in
$U_p$ thus depends only on the semistable Jordan--H\"older factors.
\end{proof}

\begin{lemma}\label{lem:chart}
On the quotient of $U_p$, the trace is identified with the function
induced by
\begin{equation}\label{eq:localpotential}
 \Tr(X[Y_1,Z])+\sum_{\ell=1}^h\Tr(U_\ell V_\ell),
 \qquad h=(|Q_1|-|Q_0|-2)/2,
\end{equation}
on an invariant principal open in the affine quotient of $3+2h$
matrices of size $n$ by simultaneous conjugation. This open contains
the entire locus $U_\ell=V_\ell=0$ for all $\ell$. The coordinates
commute with taking direct sums.
\end{lemma}

\begin{proof}
The zero edges in the bipartite graph form the union of the three
matchings attached to the rays of the cone of $p$, by~\eqref{eq:arrow}.
Their shape is the one in~\cite[Proposition 3.4]{CHT}. We give the
topological argument to specify exactly what is needed of the embedding.

An edge incident to a node of degree one in this union belongs to
all three matchings and is an isolated pair. Remove these pairs and
call the remaining graph $K$. Its nodes have degree two or three.
The differences of the three matchings, with edges oriented from black to white, give
cycles supported on $K$
whose homology classes span $H_1(\mathbb T^2,\Q)$ by Poincar\'e duality,
since the three points of the triangle are not collinear. Thus $K$
cannot consist of disjoint circles, whose homology classes have zero
intersection pairing. Let $s>0$ be the number of trivalent nodes.
The complement of a small open regular neighbourhood of $K$ is
connected by connectivity of the live dual graph. Indeed every
component meets a face of the dimer and all faces are connected
across live edges. Its Euler characteristic is $-\chi_{\rm top}(K)=s/2$.
A connected orientable surface with boundary and positive Euler
characteristic is a disk. Hence $s=2$ and $K$ is connected, since
its neighbourhood has just one boundary component.
At each bivalent node the two edge labels are complementary subsets
of the three matchings. At a trivalent node each label is a singleton.
Thus each chain between trivalent ends has odd length. Bipartiteness
excludes a chain returning to the same node. There are three chains
between the two nodes, which have opposite colours.

Contract each connected component of the zero graph to a vertex
and take a spanning tree in the resulting graph of live edges.
Call its edges $B$. Adding the isolated pairs and $B$ to $K$ attaches
trees inside the disk and still leaves one face. The live edges
outside $B$ therefore give a connected dual graph on $Q_0$.
Euler's formula gives exactly $|Q_0|-1$ such edges, so their dual
arrows form a spanning tree of $Q$. Put their matrices equal to the
identity by base change. This uses only inverses of live matrices,
and the residual group is the diagonal $\GLn$. The stability character
restricts trivially to this group. Equivalently, the tree identifies
the quotient stack with the simultaneous conjugation stack on the
remaining matrices, with the determinants for $B$ inverted. Its good
quotient is the corresponding affine principal open.

Root the tree $B$ at $K$ and remove the isolated pairs from the leaves
inwards. At a leaf let $U$ be the zero edge and $V$ its live link to
the parent. The terms at its two nodes and the parent node have,
up to an overall sign, the form on the left below. The cyclic word
$A$ uses the remaining edges at the parent.
\[
 \Tr(U-UV+VA)=\Tr((A-U)(V-I)+A).
\]
The new paired matrices are $A-U,V-I$. The remaining potential is
the parent word with the live link set to $I$. Its former invertibility
condition is $\det(I+V')\ne0$ for $V'=V-I$, and this pair never
enters a later substitution.

On each chain of length at least three, take the first two edges $U,V$
from a trivalent end. The term at the intervening node is quadratic.
For the remaining words $A,B'$ at the outer nodes we have
\[
 \Tr(AU-UV+VB')=\Tr((A-V)(U-B')+AB').
\]
This replaces the three nodes by one of the outer colour and shortens
the chain by two. In both identities the remaining words involve
neither $U$ nor $V$. The substitutions are invertible polynomial
changes of matrix variables equivariant for conjugation. A minus
sign on a pair can be absorbed in one variable.

The last contraction splices the cyclic orders at the two outer
nodes, so the ribbon graph still has one face. With three edges
between two nodes, the two ambient cyclic orders must agree, since
opposite orders would give three faces. The two colours read the
words in opposite directions in the potential. Relabelling the three
remaining matrices gives the commutator in~\eqref{eq:localpotential}.
Counting the remaining matrices after fixing the dual tree gives
the stated $h$. All determinant conditions hold on the zero section
of the pairs, and every operation used respects direct sums.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:diagonal}]
In the tree coordinates a subrepresentation of weight zero has the
same subspace at every vertex by Lemma~\ref{lem:saturated} and the
identity arrows. Thus stability in this chart is equivalent to absence
of a common nonzero proper invariant subspace. The changes of
coordinates and their inverses preserve this condition. Two of the
three free matrices can generate the full matrix algebra with all
paired variables zero. In particular the stable locus for $Q$ is
nonempty.

Apply Lemma~\ref{lem:delete}(1) on the full matrix quotient, then
restrict to the principal open of Lemma~\ref{lem:chart}. Both loop
quivers admit simple representations. For the three-loop potential
$\Tr(X[Y_1,Z])$, Davison's theorem~\cite[Convention 3.6 and Theorem 5.1]{DPre}
identifies the sheaf with the pushforward of $\vic_{\A^3}$ from the
scalar triples. For $n=1$ the critical equations in the chart just
set the paired variables to zero, giving an open $\A^3$ of $Y$.
By compatibility with direct sums, the scalar triples for arbitrary
$n$ are precisely the image of this open under $\Delta_n$.

The opens so obtained cover $Y$. In fact each contains the toric
affine chart of its fixed point by the divisor formula~\eqref{eq:arrow}.
The image of $\Delta_n$ is closed. The Jacobi equations define a closed
subspace of the thin quotient, and the diagonal followed by direct
sum is finite by~\cite[Lemma 2.1]{MR}. In the above charts the three
normalized traces $\Tr(X)/n,\Tr(Y_1)/n,\Tr(Z)/n$ recover the scalar
coordinates, giving a closed immersion locally along this image.
Lemmas~\ref{lem:polysupport} and~\ref{lem:mixed} exclude every other
support. The local identifications on the small diagonal glue after
choosing a common normalization at one point of the dense torus.
Indeed the overlaps there are nonempty opens of the irreducible
variety $Y$, and an automorphism of the constant rank-one object
on a connected open is a scalar.
For gluing morphisms use~\cite[Theorem 2.21(i)]{BBDJS} on the
product with $\C^*$ under the equivalence~\cite[(26)]{DM}.

Finally choose a one-parameter subgroup in the interior of the cone
of $X$ avoiding the spans of all lower-dimensional cones of the
resolution fan. It contracts $X$ to the origin and has isolated fixed
points on $Y$. The limits on $Y$ exist by properness over $X$. Its
filtrable attracting decomposition consists of affine spaces
\cite[Section 1.2]{HRV}. The compactly supported long exact sequences
therefore give pure even Tate cohomology. The triangulation has
$b+i$ vertices, $2b+3i-3$ edges and $b+2i-2$ triangles by Euler's
formula and edge incidence. Summing torus orbits gives
\[
 [Y]=(\LL-1)^3+(b+i)(\LL-1)^2+(2b+3i-3)(\LL-1)+b+2i-2
 =\LL^3+(b+i-3)\LL^2+i\LL .
\]
Purity and parity recover the individual multiplicities. The virtual
shift is $\LL^{-3/2}$, as asserted.
\end{proof}

\section{Purity of the critical cohomological Hall algebra}\label{sec:all}

The proof of Corollary~\ref{cor:pure} excluded all radical inputs
from the brackets in wall crossing. We can now work with the full
ordered product, since Theorem~\ref{thm:diagonal} supplies the missing
diagonal input. Throughout this section we use actual cohomologically
graded monodromic mixed Hodge structures.

\subsection{One stability in each dimension}
\begin{lemma}\label{lem:oneweight}
For each $d\ne0$ some weight $\lambda\in d^\perp$ makes
$\cH_\lambda(d)$ pure of half-Tate type.
\end{lemma}
\begin{proof}
For $d=me_j$ use the calculation of $H(B\GL_m,\Q)$ in
Section~\ref{sec:pure}. For $d\notin R$ with larger support use
Proposition~\ref{prop:nonrad}. The critical locus is empty, so the
vanishing cycles are zero.

For a nonconstant vector in $R$, take the perturbation used in
Sections~\ref{sec:wall} and~\ref{sec:local}. By Lemma~\ref{lem:detect}
and Propositions~\ref{prop:strip} and~\ref{prop:matrix}, the critical
stack is empty or isomorphic to $[\Mat_m(\C)/\GL_m(\C)]$.
The proof of Lemma~\ref{lem:cycles} gives the normalized vanishing
cycles themselves on this stack. The normal quadratic factor cancels
the virtual twist and its equivariant sign local system is trivial.
We obtain the constant object on a smooth stack of dimension zero.
This is a vector bundle over $B\GL_m$ and its dual compactly supported
cohomology is $H^\bullet(B\GL_m,\Q)$ by duality and homotopy invariance.

Finally let $d=n\delta$. Choose $\lambda$ with integral kernel
$\Z\delta$. It is thin generic and the zero slope satisfies the
genericity condition of~\cite[Definition 3.1]{DM}. By
\cite[Theorem 4.10, (62)]{DM}, $\cH_\lambda(n\delta)$ is the
$n$-th component of the symmetric algebra on
\[
 \bigoplus_{a\ge1}
 H(B\C^*,\Q)_{\vir}\otimes
 \bigl(\LL^{-3/2}\otimes H^\bullet(Y_\lambda,\Q)\bigr)
\]
with the $a$-summand placed in dimension $a\delta$. Here we used
Theorem~\ref{thm:diagonal} and duality. The same finite-box argument
as in Section~\ref{sec:pure} allows rational models for the individual
quotients. Each component is pure of half-Tate type.
\end{proof}

\subsection{All semistable stacks}
We prove the stack assertion of Theorem~\ref{thm:all} by induction on
$|d|$, starting with the unit. For a real weight $\lambda$, the
semistable coefficient in dimension $a\ne0$ at slope $\mu_\lambda(a)$
is $\cH_{\lambda-\mu_\lambda(a)|\cdot|}(a)$. Apply the first
isomorphism of~\cite[Corollary 4.13]{DM} using the weight from
Lemma~\ref{lem:oneweight}. The one-slope summand in dimension $d$
is pure of half-Tate type by the lemma. In every other summand all
factors have smaller total dimension, so the induction hypothesis
applies. Tensor products and the half-Tate shifts in the twisted
product preserve this purity. Hence $\cH_0(d)$ is pure of half-Tate
type. Apply the same decomposition at an arbitrary $\theta\in d^\perp$.
Its one-slope summand is $\cH_\theta(d)$, which inherits the property.
These operations are finite in each cohomological degree at fixed $d$.

For the parity, choose any perfect matching. Its arrow spaces have
total dimension $h$ and give a vector bundle over the remaining
representation space on which the function is fibrewise linear.
Let $Z$ be the common zero locus on the base of the coefficients of
this linear function. Equivariant dimensional reduction
\cite[Corollary 6.7]{DP} gives
\begin{equation}\label{eq:reduction}
 \cH_0(d)\cong
 \LL^{-\chi(d)/2-h}\otimes H_c^\bullet([Z/G_d],\Q)\dual .
\end{equation}
Indeed the matching action has weight one on the fibre and weight
zero on the base. The reduced function is zero, and the rank $h$
bundle over $Z$ contributes $\LL^h$ before dualizing.
The untwisted cohomology on the right has trivial monodromy.
The monodromy of $\LL^{k/2}$ is $(-1)^k$ by~\cite[Remark 3.7]{DPos}, so purity forces
$k\equiv\chi(d)\pmod2$ in $\cH_0(d)$. Each semistable summand inherits
the parity. This also proves purity of Tate type and evenness for
$H_c^\bullet([Z/G_d],\Q)\dual$, the equivariant Borel--Moore groups
in the stack convention, for every matching. The dimensional
reduction was used only on the full representation space.

\subsection{The moduli space at a wall}
For $d$-general $\theta$ the symmetric degree one summand used at
the end of Section~\ref{sec:pure} applies equally to $d\in R$.
In particular $\LL^{1/2}\otimes\BPS_\theta(d)$ is a summand of
$\cH_\theta(d)$. This proves the claimed purity and opposite parity
in all general directions, also with compact supports by duality.

\begin{lemma}\label{lem:refine}
If $\theta'$ refines $\theta$, there is a projective map
$p:\cM_{\theta'}(d)\to\cM_\theta(d)$ over $\cM_0(d)$ and
$\cB_\theta(d)$ is a direct summand of $Rp_*\cB_{\theta'}(d)$
without any shift.
\end{lemma}
\begin{proof}
By the sign conditions,
\[
 V_d^{\theta\text{-}\mathrm{st}}\subset
 V_d^{\theta'\text{-}\mathrm{st}}\subset
 V_d^{\theta'\text{-}\ssm}\subset V_d^{\theta\text{-}\ssm}.
\]
The good quotient gives the map. It is projective by its graph
factorization, since both spaces are projective over the affine
quotient. Compare the proof of~\cite[Proposition 3.3]{Rei}.
If the first open is empty the summand is zero by definition.
Otherwise the map is an isomorphism over the image of the
$\theta$-stable open in the $\theta$-quotient. Indeed a semistable representation with stable
associated graded is already stable, and both geometric quotients
on this open agree. The open is dense by irreducibility.

Apply the decomposition theorem to $Rp_*\IC_{\cM_{\theta'}(d)}$
in ordinary Hodge modules. The intermediate extension from the common
stable open gives $\IC_{\cM_\theta(d)}$ in perverse degree zero.
The two spaces have equal dimension. Applying $\ph_{\bar f_{\theta,d}}$
and restoring the common virtual normalization proves the claim by
proper pushforward~\cite[Proposition 2.13]{DM}.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:all}]
Every weight admits a $d$-general refinement by avoiding finitely many
proper hyperplanes in $d^\perp$. Take ordinary or compactly supported
cohomology in Lemma~\ref{lem:refine}. The resulting direct summand
inherits both purity and parity from that refinement.
\end{proof}

\section{Lefschetz operators and change of stability}\label{sec:wallsBPS}

The projection to the affine quotient plays two roles. Away from the
radical it reduces the study of BPS cohomology to a projective fibre.
In the radical it puts the complexes for different stability parameters
on the same space, where they can be compared by wall crossing.

\subsection{Support over the origin}
\begin{lemma}\label{lem:point}
If $d\notin R$, then $\operatorname{Supp}\cB_\theta(d)\subset
q_{\theta,d}^{-1}(0)$ for every $\theta\in d^\perp$.
\end{lemma}
\begin{proof}
First suppose $\theta$ is $d$-general. A finite-dimensional $J$-module
decomposes into generalized eigenspaces for the centre. If a summand
$N$ has character $x$ different from the toric origin $o$, choose a
central element separating $x$ from $o$. Recall from
Section~\ref{sec:thin} that the vertex simples $S_j$ all have
central character $o$.
The actions of the centre on the two arguments of $\Ext^\bullet_J(S_j,N)$
coincide. Their distinct generalized eigenvalues force all these groups
to vanish. The resolution in Lemma~\ref{lem:det} gives
\[
 0=\sum_a(-1)^a\dim\Ext^a_J(S_j,N)=\langle e_j,\dim N\rangle .
\]
Thus $\dim N\in R$. For a semistable module of dimension $d$, each
central summand has weight zero since both it and its complement are
submodules. Generality forces each nonzero summand to have dimension
a positive rational multiple of $d$. This excludes every $x\ne o$.

By the corner identification in Section~\ref{sec:thin}, every
positive-length closed path based at $j$ belongs to $\mathfrak m_o\varepsilon_j$,
where $\mathfrak m_o$ is the maximal ideal of $o$. Indeed it acts
by zero on $S_j$. If $\mathfrak m_o^b$ kills the module, then every
path of length at least $b|Q_0|$ acts by zero. Divide the path into
$b$ pieces of length at least $|Q_0|$, take one closed subpath in
each, and move its central factor to the front. Thus semisimplification
as a $Q$-representation gives zero arrows. Lemma~\ref{lem:polysupport}
proves the assertion for general weights. For any other weight, apply
Lemma~\ref{lem:refine} to a general refinement. This last step concerns
the support of the sheaf, without a restriction on central characters
of all semistable modules on the wall.
\end{proof}

\subsection{Primitive multiplicities}
Write $q=q_{\theta,d}$ and $K_{\theta,d}=Rq_{\theta,d,*}\cB_\theta(d)$.
Let $\ell$ be the first Chern class of a $q$-ample line bundle.
For every $d\ne0$ we have relative hard Lefschetz
\begin{equation}\label{eq:relativeHL}
 \ell^j:\pH^{-j} K_{\theta,d}\xrightarrow{\ \sim\ }
 \pH^j K_{\theta,d}(j)\qquad (j\ge0).
\end{equation}
If the stable open is empty, both sides vanish. Otherwise apply
relative hard Lefschetz for polarizable Hodge modules
\cite[Theorem 1.4]{Sai} to the ordinary intersection complex $I$ on
$\cM_\theta(d)$. We obtain
\[
 \ell^j:\pH^{-j}Rq_* I\xrightarrow{\ \sim\ }\pH^j Rq_* I(j).
\]
One can embed the affine quotient in affine space and use a high
power of the relatively ample bundle to embed the source in its
product with projective space. This reduces to the smooth ambient
projection with the Hodge module supported on the source.
Apply the monodromic vanishing cycles of $\bar f_{0,d}$. They are
perverse exact and commute with projective pushforward. To verify
compatibility with $\ell$ on perverse cohomology, use the faithful
functor~\cite[(28)]{DM}. In the nearby-cycle triangle the maps
commute with the action of cohomology classes on the source by
pullback and the projection formula. Proper base change thus
identifies the resulting map with cup product by the restricted
class. Restoring the common virtual twist gives~\eqref{eq:relativeHL}.

\begin{proof}[Proof of Theorem~\ref{thm:walls}\textup{(1)} and \textup{(4)} for $d\notin R$]
By Lemma~\ref{lem:point} all the perverse cohomology objects of
$K_{\theta,d}$ are supported at zero. For these objects
perverse cohomology is ordinary cohomology of the point. This gives
the asserted isomorphisms. Ordinary and compactly supported
cohomology agree since $q^{-1}(0)$ is projective.

Let $\theta'$ refine $\theta$ and let $p$ be as in
Lemma~\ref{lem:refine}. Suppose first that the $\theta$-stable open
is nonempty. Apply the decomposition theorem and relative hard
Lefschetz first to $p$. For $I'=\IC_{\cM_{\theta'}(d)}$, splitting
off the summand from the common stable open gives
\[
 Rp_* I'\cong I\oplus
 \bigoplus_{r\ge0}\bigoplus_{j=0}^r A_{-r}(-j)[r-2j].
\]
Here $A_{-r}$ is the primitive part in degree $-r$, with $I$ removed
at $r=0$. Indeed over the common open only degree zero occurs, so its
intermediate extension is primitive and splits by semisimplicity.
The $A_{-r}$ are polarizable pure Hodge modules. Apply the same
decomposition to $Rq_* A_{-r}$, writing $A_{-r,-s}$ for its primitive
part in degree $-s$. Apply $\ph_{\bar f_{0,d}}$ only after these two
decompositions. Each resulting primitive object, up to shift and
twist, is a summand of the total direct image from $\theta'$ and
hence supported at zero. Write $m_{rs}$ for the dimension of this
point object. Normalizing both sides identically gives
\[
 P_{\theta',d}(z)-P_{\theta,d}(z)
 =\sum_{r,s\ge0}m_{rs}[r]_z[s]_z .
\]
The identity $[r]_z[s]_z=\sum_{a=0}^{\min(r,s)}[r+s-2a]_z$ proves
the difference formula. If the $\theta$-stable open is empty, the
polynomial on the wall is zero by definition and the formula
follows from hard Lefschetz on the refined side alone.
\end{proof}

For $d\notin R$ the coefficients are symmetric and unimodal on the
allowed parity. Writing $b_j^\theta$ for the coefficient of $z^j$
at fixed $d$, we have for every refinement $\theta'$ and all $j\ge0$
\[
 b_j^{\theta'}-b_{j+2}^{\theta'}\ \ge\
 b_j^\theta-b_{j+2}^\theta\ \ge0 .
\]
There is no comparison here between incomparable chambers. The
hypothesis on $d$ matters even at a general weight. For $d=\delta$,
Theorem~\ref{thm:diagonal} gives ordinary BPS cohomology in degree
$-3$ but none in degree $3$.

\begin{example}\label{ex:wall}
Take the McKay quiver of $\frac13(1,1,1)$ with three arrows from
$j$ to $j+1$ modulo three, and $d=(1,1,2)$. This is the triangular
grid quotient with charge $2/3$ and one interior lattice point by the triangle calculation in
Section~\ref{sec:count}. Here $\theta_d=(3,-3,0)$.
Write $a$ for the three scalars from vertex zero, $B$ for the $2\times3$
matrix of columns from vertex one and $C$ for the $3\times2$ matrix
of rows from vertex two. The alternating cubic potential
$\sum_{i,j,k=1}^3\epsilon_{ijk}a_i(CB)_{kj}$ pairs $a$ with the
skew part of $CB$, where $\epsilon_{123}=1$.

The zero weight has simple $Q$-representations, for instance when
$a\ne0$ and both matrices have rank two. Nevertheless $\cB_0(d)=0$.
Indeed $(3,-5,1)$ refines zero and admits no semistable $J$-module.
If $a=0$, the subrepresentation at vertex zero has positive weight.
If $a\ne0$, differentiating in $B$ gives $a_i C_j=a_j C_i$ for the
rows of $C$. Their common kernel at vertex two destabilizes.
Now apply Lemmas~\ref{lem:polysupport} and~\ref{lem:refine}.

For $\theta'=(-1,3,-1)$ no nonzero proper subvector has weight zero.
Stability is equivalent to generation at vertex one, that is, $B$
has rank two and $C\ne0$. Fix $B$ and put
$U=\C^3/\ker B$. The map $C\mapsto\operatorname{skew}(CB)$ has kernel
$\Sym^2 U\dual$, since a symmetric form vanishing on $\ker B$ in
one variable descends in both variables. The kernel has dimension
three, so the map is onto. Locally over the full-rank matrices the
potential is a sum of three hyperbolic pairs. The critical equations
are $a=0$ and $CB$ symmetric. Modulo bases, the choice of $\ker B$
gives $\PP^2$ and the nonzero symmetric form up to scale gives the
projective bundle $\PP(\Sym^2 U\dual)$ over it. The three pairs have
trivial orientation as in Lemma~\ref{lem:delete}. Hence
\[
 P_{\theta',d}(z)-P_{0,d}(z)=z^{-4}(1+z^2+z^4)^2
 =[4]_z+[2]_z+[0]_z .
\]
\end{example}

\subsection{Relative invariance in the radical}

For symmetric quivers, Toda compares the direct images of vanishing
cycles in~\cite[Lemmas 4.7 and 4.10]{Toda}. For almost symmetric stacks,
see the wall-crossing isomorphisms of~\cite[Propositions 7.3.4 and 7.3.6]{BDIKP}.
Here the argument needs only that the chosen dimension vector lies in
the radical. It works for any finite quiver with a polynomial potential.
We first compare ordinary intersection complexes with
zero potential, for which projective direct images split. The trace
of the given potential is a function on the common affine base.

\begin{proof}[Proof of Theorem~\ref{thm:walls}\textup{(2)}]
Write $d=mv$ with $v$ primitive. We have $v\in R$. Perturb each
$d$-general weight within $d^\perp$ as in Section~\ref{sec:pure},
preserving all signs through $d$, so that equal slopes imply
proportionality. Denote a perturbed weight by $\lambda$. For any
$a\ne0$ put $\eta_a=\lambda-\mu_\lambda(a)|\cdot|$. Define
\[
 D_{\lambda,a}=Rq_{\eta_a,a,*}\vic_{\cM_{\eta_a}(a)}
\]
if there is a stable representation, and set it to zero otherwise.
It is a complex on $\cM_0(a)$ independent of the potential. In this subsection the potential is set to zero until the last step of the comparison.

Use the split Grothendieck groups of monodromic mixed Hodge modules
on the spaces $\cM_0(a)$ with rational coefficients. Record perverse
degree by $t$, writing
$[K]_{\rm gr}=\sum_j[\pH^j K]_\oplus t^j$ and
$u=[\mathsf T]_\oplus t$ with $\mathsf T=\LL^{1/2}[1]$.
Allow Laurent series bounded below in $t$ at each dimension, and
complete in total dimension as in~\eqref{eq:gradedwall}.
Untwisted multiplication is external product followed by direct
image under addition of semisimple representations. This map is
finite by~\cite[Lemma 2.1]{MR}. The product is commutative on
classes and biexact on the hearts~\cite[Proposition 3.5]{DM}.
Twist the product in dimensions $a,b$ by $u^{\langle b,a\rangle}$.
This is the relative grading convention of~\cite[(48)]{DM}.

For zero potential, the relative wall-crossing isomorphism
\cite[Theorem 4.12, (68)]{DM} says that the ordered product of
the following factors in decreasing slope is independent of $\lambda$. More precisely, its factors are
\[
 F_{\lambda,\mu}=
 \left[\Sym_{\oplus}\left(
 \bigoplus_{\mu_\lambda(a)=\mu}
 D_{\lambda,a}\otimes H(B\C^*,\Q)_{\vir}\right)\right]_{\rm gr}.
\]
Here $\Sym_{\oplus}$ uses the direct sum map on the affine quotients
with its graded symmetry. At fixed dimension only finitely many
symmetric degrees occur, and in fixed perverse degree the sums are
finite as well. Each factor has constant term one.

If $a+b=kv$, then $\langle b,a\rangle=k\langle v,a\rangle=0$.
Consequently every iterated bracket of length at least two in total
dimension $kv$ vanishes, by considering its outermost bracket.
Taking the ordinary logarithm of the ordered product therefore
recovers the $kv$ coefficient of $\log F_{\lambda,0}$ for every
$1\le k\le m$. The zero-slope factor is supported on multiples of
$v$, so exponentiation on this ray recovers $F_{\lambda,0}$ through
degree $m$ independently of $\lambda$.

We recover the complexes $D_{\lambda,kv}$ successively. Assuming the
result for smaller positive multiples, the symmetric powers with
at least two inputs in dimension $kv$ agree by the isomorphisms
already obtained. Subtracting their classes leaves
\[
 [D_{\lambda,kv}]_{\rm gr}\,\frac{u}{1-u^2}.
\]
The scalar is invertible in the Laurent series ring. The resulting
equality of graded classes is an isomorphism in every perverse degree,
by finite length and Krull--Schmidt as in Section~\ref{sec:pure}.
For fixed $kv$ the nonzero IC terms have the same normalization,
since the nonempty stable loci have dimension $1-\chi(kv)$.
Removing this twist recovers the ordinary Hodge modules by the
fully faithful embedding into the monodromic category
\cite[Section 2.1]{DM}. Projective direct images of ordinary pure
intersection complexes split as sums of their shifted perverse
cohomology objects by the decomposition theorem. This proves the
induction assertion as an isomorphism of complexes.

In degree $d$ apply $\ph_{\bar f_{0,d}}$ to the isomorphism before
restoring the virtual twist. Commutation with proper pushforward
gives the assertion for the original weights.
\end{proof}

For example, put $\pi:Y_\sigma\to X$ as in Section~\ref{sec:thin},
and write $j_n:X\to\cM_0(n\delta)$ for the map given by $n$ copies
of the affine semisimplification of a thin module. To see that it
is defined, traces of cycles are regular functions on $Y_\sigma$
and descend since $\pi_*\OO_{Y_\sigma}=\OO_X$ by normality.
Equivalently the morphism to the affine quotient factors through
the affinization. For any $n\delta$-general $\sigma$, the common
direct image in Theorem~\ref{thm:walls}(2) is
$j_{n,*}R\pi_*\vic_{Y_\sigma}$ by Theorem~\ref{thm:diagonal}.
Indeed $j_n\pi=q_{\sigma,n\delta}\Delta_n$ and $j_n$ is a closed
immersion. At a fixed vertex $j$, each $c\in Z(J)$ gives a linear
combination of cycles representing $c\varepsilon_j$ by the corner identification.
The trace of that combination divided by $n$ pulls back to $c$,
so the map on affine coordinate rings is surjective.

\subsection{Relative purity}\label{sub:relative}
\begin{proof}[Proof of purity in Theorem~\ref{thm:walls}\textup{(3)}]
First fix a nonempty proper interval $S$ of strips, put $v=n\delta+\one_S$, and fix $m\ge1$.
Use the weight $\tau$ of Section~\ref{sec:count} for $mv$.
As $v$ is primitive, we may arrange that the integral kernel is
$\Z v$, without changing any relevant semistable open.
Under~\eqref{eq:stack} the restriction of $p_{\tau,mv}$ to the critical
locus factors as
\[
 [\Mat_m/\GL_m]\xrightarrow{\,h_m\,}\Sym^m\A^1
 \xrightarrow{\,k_m\,}\cM_\tau(mv).
\]
Here $h_m$ records the characteristic polynomial, viewed as an
unordered list of roots. To define $k_m$, take the stable Kronecker
pair $P_n$ of Proposition~\ref{prop:matrix} with the line coordinate
$z$ acting by a scalar $\lambda$. Applying Lemma~\ref{lem:embedding}
gives an algebraic family $F_\lambda$ of stable modules of dimension
$v$. Send $(\lambda_1,\ldots,\lambda_m)$ to the class of
$\bigoplus_a F_{\lambda_a}$. This descends through the symmetric
quotient. The factorization holds on matrices with distinct
eigenvalues and hence everywhere by reducedness and separatedness.

In fact $q_{\tau,mv}k_m$ is a closed immersion. The character dual
to $w$ in the basis $p,u-p,w$ of Proposition~\ref{prop:geometry}
is a regular function $c\in Z(J)$ restricting to $z$ in the local
model. Fix $j\in S$. Represent $c^k\varepsilon_j$ by a linear combination
of cycles at $j$. Its trace on the affine quiver quotient pulls
back, after division by $n+1$, to $\sum_a\lambda_a^k$.
For $1\le k\le m$ these power sums generate the coordinate ring.
Thus $k_m$ itself is a closed immersion by the graph factorization
and separatedness of $q_{\tau,mv}$. For $m=1$ put $\iota_v=q_{\tau,v}k_1$.

By Lemma~\ref{lem:cycles} the normalized vanishing cycles on the
stack are the constant object on the displayed matrix stack,
extended by zero. Consequently
\[
 \pH^1 Rp_{\tau,mv,*}\bigl(\ph_{f_{mv}}\vic_{\cX_\tau(mv)}\bigr)
 \cong k_{m,*}\pH^1 Rh_{m,*}\Q .
\]
For a map $p$ from a quotient stack, $\pH^j Rp_*$ denotes the
stabilized perverse cohomology of finite-dimensional approximations
as in~\cite[Section 2.2, Remark 2.18]{DM}. Only these graded objects
are used here. To check the comparison, let $H=\GL_m\subset G=G_{mv}$
act on the multiplicity space. Use one embedding $G\hookrightarrow\GL_N$
and its restriction to $H$. The critical atlas is $G\times^H\Mat_m$
by Proposition~\ref{prop:matrix}. For a free approximation $U_i$
the common critical locus is therefore $\Mat_m\times^H U_i$ of
dimension $\dim U_i$. The dimer and Jordan ambient spaces have
dimensions $\dim U_i+c'$ and $\dim U_i$, respectively, where
$c'=\dim V_{mv}-\dim G$. The transverse factor $\LL^{c'/2}$
cancels the difference in virtual normalizations. The remaining
dimension correction is identical on the two sides, so the comparison
passes to the stable perverse degree one.

Now take degree one in relative integrality
\cite[Theorem 4.10, (61)]{DM} on the two \emph{semistable GIT quotients},
before applying $Rq_*$. The lowest degree of $H(B\C^*,\Q)_{\vir}$
is one, with coefficient $\mathsf T=\LL^{1/2}[1]$. Direct sum is finite,
so terms with two or more inputs start in perverse degree at least
two. The left side is $\mathsf T\otimes\cB_\tau(mv)$. The map $h_m$ is the
good moduli space map for the one-loop quiver with zero potential and zero
weight, whose ambient stack has dimension zero. Hence the right
side is $k_{m,*}$ of $\mathsf T$ times its BPS sheaf. Only dimension one
admits a simple $\C[z]$-module, and there the sheaf is
$\vic_{\A^1}$. Cancel $\mathsf T$, push to the affine quotient and use
part~\textup{(2)}. This proves~\eqref{eq:relstrip} for general weights.

For all other nonconstant radical directions the special weight in
Lemma~\ref{lem:oneweight} gives an empty critical stack. Use
Lemma~\ref{lem:polysupport} and part~\textup{(2)}. On the diagonal
the projective direct image of $\vic_{Y_\sigma}$ just computed is
pure in the stated degrees by the pure Hodge module direct image
theorem~\cite[Theorem 1.4]{Sai}, using a smooth ambient embedding
as in part~\textup{(1)}. The twist by $\mathsf T^{-3}$ lowers the weight
of the ordinary direct image in degree $j$ from $3+j$ to $j$.
Outside $R$ the assertion follows
from Lemma~\ref{lem:point} and Theorem~\ref{thm:all}, since the
direct image is supported at a point. This proves purity for general
weights. At any wall apply $Rq_{\theta,d,*}$ to the summand in
Lemma~\ref{lem:refine} and take perverse cohomology. Each summand
inherits the corresponding weight, and a summand of zero is zero.
This also proves every asserted vanishing on walls. It remains to
show that the primitive strip term persists on walls.
\end{proof}

The same purity holds for the perverse cohomology of the direct image
from the semistable stack by $q_{\theta,d}p_{\theta,d}$, with
coefficients $\ph_{f_d}\vic_{\cX_\theta(d)}$. Indeed, at a weight
separating all rays, \cite[Theorem 4.12, (68)]{DM} expresses the
full stack direct image in perverse degrees by symmetric products
of the BPS direct images and the virtual classifying space factors.
These operations and the graded twists preserve purity
\cite[Proposition 3.8 and (48)]{DM}. For the given $\theta$ take
the single-slope summand in~\cite[(66)]{DM}.

\subsection{Comparison over the radical locus}\label{sub:radopen}

For $0\ne d\in R$ let $U_d\subset\cM_0(d)$ consist of semisimple
$Q$-representations all of whose simple factors have dimension in $R$.
Its complement is the union of the images of
\[
 \cM_0(a)\times\cM_0(d-a)\xrightarrow{\ \oplus\ }\cM_0(d)
 \qquad (0\le a\le d,\ a\notin R).
\]
Indeed $R$ is closed under addition. The union is finite and the maps
are finite by~\cite[Lemma 2.1]{MR}, so $U_d$ is open.

\begin{lemma}\label{lem:radopen}
Suppose $q_{\eta,d}^{-1}(U_d)$ contains an $\eta$-stable
$Q$-representation for some $\eta\in d^\perp$. Then there are simple
$Q$-representations of dimension $d$. For every $\theta\in d^\perp$,
\[
 \left.(Rq_{\theta,d,*}\IC_{\cM_\theta(d)})\right|_{U_d}
 \cong \IC_{U_d},\qquad
 K_{\theta,d}|_{U_d}\cong\cB_0(d)|_{U_d}.
\]
\end{lemma}
\begin{proof}
We work before imposing the Jacobi relations. The flag estimate below
is related to the smallness argument of~\cite[Section 4]{Rei}.
Here symmetry of $\chi_Q$ is needed only on pairs of simple factors
over $U_d$. We will also allow divisible dimensions.

Set $D=1-\chi(d)$. Stratify $U_d$ by the dimensions and multiplicities
of the distinct simple factors, subdividing into locally closed strata
as needed. For $y\in S$ list the dimensions as $a_1,\ldots,a_l$,
with repetitions. Varying the simple classes independently gives
\[
 \dim S\le\sum_{h=1}^l(1-\chi(a_h)),
\]
since a simple has only scalar automorphisms. For fixed $y$ consider
representations with an ordered composition series inducing its
simple factors. The flag has $\sum_{h<k}a_h\cdot a_k$ parameters.
The diagonal blocks range over orbits of total dimension
$\sum_h(a_h\cdot a_h-1)$. The strictly upper blocks add
$\sum_{h<k}\sum_{\alpha:u\to w}(a_k)_u(a_h)_w$ parameters.
Thus the locus in $V_d$ with semisimplification $y$ has dimension at most
\[
 \dim G_d-l-\sum_{h<k}\chi_Q(a_k,a_h).
\]
There are finitely many orders, and the bound is independent of the
order since $a_h\in R$. Subtracting $\dim G_d-1$ on the stable locus
bounds the dimension of the \emph{stable part} of a fibre by
\[
 B_y=1-l-\sum_{h<k}\chi_Q(a_k,a_h),\qquad
 2B_y+\dim S\le D-(l-1).
\]
The inequality follows by expanding $\chi(d)$. The nonempty open
part of the $\eta$-stable moduli over $U_d$ has dimension $D$.
For each stratum it meets we have $B_y\ge0$, so the strata with
$l>1$ account for dimension at most $D-1$. Hence a simple exists.
The simple locus is now dense in each $\cM_\theta(d)$, since a simple
is stable for every weight and the semistable open in $V_d$ is irreducible.

To include strictly semistable points, add one source of dimension
one and $f_j>0$ arrows to each vertex $j$. Put $L=f\cdot d$ and
$t=L-1$. After rational replacement of $\theta$, give the old vertices
weights $\theta(e_j)-\epsilon$ and the source weight $\epsilon|d|$
for sufficiently small rational $\epsilon>0$. Subobjects without
the source have weight $\theta(a)-\epsilon|a|$. Those containing
it have weight $\theta(a)+\epsilon(|d|-|a|)$, where $a$ is the old
dimension vector. Choose $\epsilon|d|$ smaller than every nonzero
$|\theta(a)|$ on the finite box. Semistability then coincides with
stability and requires exactly an old semistable representation
whose framing lies in no proper subrepresentation of weight zero.
With the source basis fixed, $G_d$ acts freely on this open set
since a stable framed representation has only scalar automorphisms.
The quotient $C$ is smooth of dimension $D+t$. Forgetting the framing
and taking the respective quotient classes gives maps
\[
 C\xrightarrow{\rho}\cM_\theta(d)\xrightarrow{q_{\theta,d}}\cM_0(d),
 \qquad g=q_{\theta,d}\rho .
\]
The composite is projective by GIT, since scaling at the source
shows that the affine invariants are unchanged. Thus $\rho$ is
projective by its graph. Over the old stable locus $\rho$ is an
\'etale locally trivial $\PP^t$-bundle, as is $g$ over the simple locus.

Adding $L$ parameters to the flag count and subtracting $\dim G_d$
for the free action gives, for $y\in S\subset U_d$,
\[
 \dim g^{-1}(y)\le B_y+t,\qquad
 2\dim g^{-1}(y)+\dim S\le D+2t-(l-1).
\]
As in Lemma~\ref{lem:lowest}, a simple constituent with support $Z$
in perverse degree $k$ of $(Rg_*\IC_C)|_{U_d}$ satisfies
$D+t+k-\dim Z\le 2\dim g^{-1}(y)$ at a general $y\in Z$.
The stratum $S$ through such a point has $\dim S\ge\dim Z$, so
$k\le t-(l-1)$. A proper support misses the simple locus since the
complex there is locally constant up to shifts, giving $k<t$.
By duality no degree below $-t$ occurs, and in degree $-t$ we obtain
precisely $\IC_{U_d}$ from $H^0(\PP^t,\Q)$.

By the decomposition theorem for $\rho$, the same fibre cohomology
over the old stable locus gives $\IC_{\cM_\theta(d)}[t]$ as a direct
summand of $R\rho_*\IC_C$. Consequently
$(Rq_{\theta,d,*}\IC_{\cM_\theta(d)})|_{U_d}$ has no negative
perverse degrees, and by duality no positive ones. Its degree zero is
a summand of $\IC_{U_d}$ agreeing with it over the simple locus,
which proves the first isomorphism. Apply vanishing cycles for
$\bar f_{0,d}|_{U_d}$ and restore the common twist $\mathsf T^{-D}$.
Proper pushforward and open restriction commute with these cycles,
giving the second isomorphism.
\end{proof}

\subsection{Strip and diagonal terms on walls}
\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:walls}]
Choose a $d$-general refinement $\sigma$ of $\theta$. Every weight
refines zero, so Lemma~\ref{lem:refine} gives direct summands
\[
 \cB_0(d)\ \mid\ K_{\theta,d}\ \mid\ K_{\sigma,d},
\]
where $A\mid B$ means that $A$ is a direct summand of $B$.
If $K_{\sigma,d}|_{U_d}\ne0$ for $d\in R$, the hypothesis of
Lemma~\ref{lem:radopen} holds. Indeed $q_{\sigma,d}^{-1}(U_d)$
is then nonempty and open, and the stable locus is nonempty by the
definition of $\cB_\sigma(d)$, hence dense.

For $d=v$ a strip vector, the family $F_\lambda$ in
Section~\ref{sub:relative} satisfies
$\iota_v(\A^1\setminus\{0\})\subset U_v$. In fact the central
monomial $c$ acts by $\lambda$ and vanishes at the toric origin.
Each simple factor for $\lambda\ne0$ therefore has dimension in $R$
by the central character argument of Lemma~\ref{lem:point}.
By~\eqref{eq:relstrip} at $\sigma$, the restriction to $U_v$ is
nonzero. Lemma~\ref{lem:radopen} gives $\cB_0(v)\ne0$. Since
$K_{\sigma,v}=\iota_{v,*}\vic_{\A^1}$ is simple, both summands
are the entire object. This completes~\eqref{eq:relstrip} at all
weights and proves that the difference in part~\textup{(4)} is zero
for all nonconstant $d\in R$.

For $d=n\delta$ recall that $K_{\sigma,d}=j_{n,*}R\pi_*\vic_{Y_\sigma}$.
The same central character argument gives
$j_n(X\setminus\{o\})\subset U_d$, and $j_n(o)=0$ by the path
nilpotence in Lemma~\ref{lem:point}. The restriction to $U_d$ is
nonzero since $\pi$ is birational. Write
\[
 K_{\theta,d}\cong\cB_0(d)\oplus C_\theta .
\]
Since $K_{\theta,d}$ is a summand of $K_{\sigma,d}$, its support
lies in $j_n(X)$. Over $U_d$ the first summand is already isomorphic
to the whole restriction by Lemma~\ref{lem:radopen}. Taking perverse
cohomology there and using finite length gives $C_\theta|_{U_d}=0$.
Thus $C_\theta$ is supported at zero.

For $j>0$ the perverse degrees $\pm j$ of $K_{\theta,d}$ come
entirely from $C_\theta$, since $\cB_0(d)$ is perverse. Their
dimensions at zero agree by~\eqref{eq:relativeHL}. For a complex
supported at a point these are also the dimensions of its ordinary
cohomology in degrees $\pm j$. Moreover $H^\bullet(\cM_0(d),C_\theta)$
is a summand of the ordinary cohomology at $\sigma$, whose polynomial
by Theorem~\ref{thm:diagonal} and duality is
\[
 P_{\sigma,n\delta}(z)=z^{-3}+(b+i-3)z^{-1}+iz .
\]
Only degrees $-1$ and $1$ can therefore occur in $C_\theta$.

To compute the multiplicity at zero stability, put
$P=j_{n,*}\pH^0 R\pi_*\IC_{Y_\sigma}$. Since $\cB_0(d)$ is perverse,
it is a summand of $\pH^0 K_{\sigma,d}=P\otimes\mathsf T^{-3}$.
Artin vanishing on the affine quotient gives
$H^{>0}(\cM_0(d),P)=0$ by~\cite[Theorem 2.0.1]{dC} applied to the
underlying perverse sheaf of the ordinary Hodge module $P$.
The same holds after tensoring with $\mathsf T^{-3}$ by K\"unneth,
as this factor has degree zero, and hence for $\cB_0(d)$.

Thus $k_{\theta,n}$, the
coefficient of $z$ in $P_{\theta,n\delta}$, is the multiplicity
of the pair. It vanishes at zero stability and equals $i$ at every
$\delta$-general weight by Theorem~\ref{thm:diagonal}.
Subtracting $i[1]_z$ from $P_{\sigma,n\delta}$ gives the polynomial
at zero. This proves~\eqref{eq:wall-diag}. Lemma~\ref{lem:refine}
makes $k_{\theta,n}$ weakly increasing under refinement, so the
diagonal difference is $(k_{\theta',n}-k_{\theta,n})[1]_z$.
Together with the nonradical case this proves part~\textup{(4)}.
\end{proof}

\section{Framed cohomology and crystal counts}\label{sec:frames}

We separate the two uses of the torus action. Independent scalings of
the framing vectors distinguish the crystals. A perfect matching then
determines the sign at each fixed point.

\subsection{The shift for a fixed framing}
Add one source $\infty$ of dimension one and $f_j$ arrows from it to
$j$ for each $j\in Q_0$. Keep the potential $W$ unchanged. Write
$L=f\cdot d$ and $D=L-\chi(d)$. For $d=0$ the cyclic space is a point
and there is one tuple of empty crystals. We assume $d\ne0$ below.

\begin{lemma}\label{lem:frameparity}
The compactly supported cohomology of $C_{f,d}$ with coefficients
in $\cV_{f,d}$ is pure of half-Tate type and vanishes outside degrees
congruent to $D$ modulo two.
\end{lemma}
\begin{proof}
First include the change of basis at the source. The full stack is
the total space of a vector bundle of rank $L$ over
$\cX_0(d)\times B\C^*$. Its potential is pulled back from $\cX_0(d)$.
Smooth pullback of vanishing cycles and the vector bundle formula
give the normalized dual compactly supported cohomology
\[
 \LL^{(1-L)/2}\otimes H^\bullet(B\C^*,\Q)\otimes\cH_0(d).
\]
Here the change of stack dimension is $L-1$. Theorem~\ref{thm:all}
makes this pure of half-Tate type and of parity $1-L+\chi(d)$.

Take the weight $|d|$ at the source and $-1$ at all old vertices.
A subrepresentation containing the source has positive weight
unless it is the whole representation. Thus semistability is exactly
generation by the framing, and every semistable representation is
stable. The matching still gives a grading of weight one on the
potential. Wall crossing~\cite[Corollary 4.13]{DM} for the enlarged
quiver makes the cohomology of the cyclic stack a direct summand of
the preceding expression.

With the basis at the source fixed, stabilizers on the cyclic open are
trivial and the quotient is smooth of dimension $D$ when nonempty.
The common scalar in the enlarged change-of-bases group acts trivially.
Splitting off this scalar identifies the cyclic stack with
$C_{f,d}\times B\C^*$. Its normalized cohomology has the extra
factor $\LL^{1/2}\otimes H^\bullet(B\C^*,\Q)$. Removing it and
dualizing gives the assertion.
\end{proof}

\subsection{Fixed cyclic quotients}
On the smooth cyclic atlas the derivatives of the trace are the
Jacobi equations. Thus the critical scheme parametrizes quotients of
the left projective module $P_f=\bigoplus_{\alpha=1}^s J\varepsilon_{i_\alpha}$.
Choose one lift of each vertex to the universal cover of the torus.
For each arrow take the deck translation from the chosen lift of its
target to the end of the lift starting at the chosen source.
These elements of $\Z^2$ give the arrow weights of a two-dimensional
torus $T_0$. Each face has weight zero, so $T_0$ preserves $W$.
Let $T_F=(\C^*)^s$ act by independently rescaling the generators.
These actions commute. Put $T'=T_0\times T_F$.

\begin{lemma}\label{lem:fixed}
The $T'$-fixed critical points are indexed by ordered tuples of
crystals with total colour vector $d$. At each such point the tangent
space of the critical scheme has no nonzero $T'$-invariant vector.
\end{lemma}
\begin{proof}
The kernel of a $T_F$-fixed quotient splits as
$I=\bigoplus_\alpha I_\alpha$ with $I_\alpha\subset J\varepsilon_{i_\alpha}$.
The tangent space to the quotient scheme at $I$ is
$\Hom_J(I,P_f/I)$, as seen by lifting elements of the kernel over
the dual numbers and taking their first-order parts modulo $I$.
Taking $T_F$-invariants leaves precisely
\[
 \bigoplus_{\alpha=1}^s\Hom_J(I_\alpha,J\varepsilon_{i_\alpha}/I_\alpha).
\]
It suffices to study a single generator. We give the argument for
fixed points and their first-order deformations together, following
the path description of~\cite[Lemmas 2.8--2.9 and Propositions 6.2,
6.4]{DTil}.

Fix the initial lift. The target vertex and $T_0$-weight determine
a lifted endpoint $k$. Write $t$ for multiplication by a unit face
cycle. The unit face cycles based at each vertex agree by the Jacobi
relations, and their sum over the vertices is central. The path block
at $k$ is free of rank one over $\C[t]$, with generator $u_k$ and
$\C$-basis $t^a u_k$ for $a\ge0$. Indeed a lifted endpoint is reachable since a reversed
arrow can be replaced by a complementary face path. Any two paths
between fixed lifts agree up to adding face cycles, by cancellation
and~\cite[Lemma 2.8]{DTil}. Equivalently, after inverting $t$ a
backward arrow is its complementary path divided by $t$, and homotopies
across faces change only the power of $t$. Cancellation removes
common powers. Take $u_k$ of least matching degree. Distinct powers
have distinct matching degrees, and the relations identify basis
paths in pairs. An arrow between adjacent lifts and its complementary
path thus act on their generators by $t^e$ and $t^{1-e}$ for
$e\in\{0,1\}$.

Let $A$ be $\C$ or the dual numbers over $\C$. A fixed quotient or
a fixed first-order deformation is graded by the lifted endpoints.
In the latter case, invariance of the tangent map is precisely
homogeneity of the deformed kernel. Each quotient block is a free
$A$-module of some rank $h_k$ and has the form $A[t]/(p_k)$ with
$p_k$ monic of degree $h_k$. In fact the powers up to $h_k-1$ are a
basis modulo the maximal ideal, hence a basis over $A$. The next
power gives the monic relation.

For two adjacent lifts, call the direction acting by $1$ the direction
from $k$ to $l$. The two maps imply
$p_l\mid p_k$ and $p_k\mid t p_l$. Since a monic polynomial is
cancellable over $A$, the quotient $p_k/p_l$ is a monic divisor of
$t$, either $1$ or $t$. Off the finite support the polynomial is $1$.
Connectivity now forces $p_k=t^{h_k}$ at every lift. Thus the kernel
is monomial and admits no nontrivial fixed first-order deformation.
Its complement is exactly a set of paths closed under initial segments.
Conversely any such finite set gives a fixed quotient. There are
only finitely many for fixed $d$, since the initial segments of a
path have strictly increasing charge and hence represent distinct
classes. In a nonempty crystal its paths have length at most the
number of retained classes minus one.
\end{proof}

\subsection{The local Euler number}
\begin{proof}[Proof of Theorem~\ref{thm:crystal}]
It remains by Lemma~\ref{lem:frameparity} to compute a signed Euler
number. Let $x$ be a fixed critical point. The fixed locus in the
smooth ambient space $C_{f,d}$ is smooth at $x$. On its tangent space
the Hessian of the trace is nondegenerate. Indeed the invariant
block pairs only with itself, and its kernel is the invariant part
of the critical tangent space, zero by Lemma~\ref{lem:fixed}.

The matching action commutes with $T'$ and therefore fixes each
point of the finite fixed critical locus. It gives the trace weight
one. On the invariant tangent space the nondegenerate Hessian pairs
weights $a$ and $1-a$. These are distinct integers, so this space
has even dimension.

In a small invariant ball for a maximal compact subtorus of $T'$, the
Euler number of the Milnor fibre equals that of its fixed part.
Indeed one may use equivariant local analytic coordinates for the
compact torus, obtained by averaging a chart with identity differential.
Successive circle localization on the Milnor fibre gives the equality
as in~\cite[(10.2)--(10.5)]{JS}. Its fixed part is the Milnor fibre
of the restriction. In positive even dimension the latter is a
Morse fibre with Euler number zero, and in dimension zero it is
empty. Thus the unnormalized vanishing cycle has stalk Euler number
$1-\chi_{\rm top}(\mathrm{MF}_x)=1$ in either case. The normalization
contributes $(-1)^D$, with $D=f\cdot d-\chi(d)$.

The stalk Euler function is invariant under $T'$. Its compactly
supported Euler integral localizes to the fixed locus, since every
positive-dimensional torus orbit has Euler number zero. The function
vanishes off the critical locus. Lemma~\ref{lem:fixed} now gives
$(-1)^D$ times the stated sum of products. The common parity in
Lemma~\ref{lem:frameparity} converts this to the total dimension.
\end{proof}

In Example~\ref{ex:wall}, a single generator at vertex one gives
the chamber $\theta'=(-1,3,-1)$ since $d_1=1$. The Jacobi relations
interchange consecutive arrow labels. Paths from vertex one are
therefore monomials in three letters, with colour one plus their
degree modulo three. A crystal of colour vector $(1,1,2)$ contains
the constant, two of the three letters and one of the three
quadratic monomials in those two letters. This gives nine crystals,
in agreement with the projective bundle calculation. With two
labelled generators at vertex one, exactly one crystal must be empty,
so the total dimension is eighteen.

\section{Positive factors of the framed series}\label{sec:positive}

We first prove positivity by crossing walls one at a time. The path
will depend on the coefficient being computed. This makes it possible
to omit a prescribed collection of central rays. We then identify the
factor remaining after all central rays are omitted.

\subsection{Framing and the order of multiplication}
Until we return to the dimer we use a finite quiver with a polynomial potential admitting a cut
(a set of arrows giving the potential degree one when those arrows
have degree one and all others degree zero). For a graded monodromic
mixed Hodge structure $E$ write
\[
 w_t(E)=\sum_{k,l}(-1)^k(-t)^l\dim\operatorname{Gr}^W_l E^k .
\]
This character is multiplicative by~\cite[Proposition 3.5]{DM}.
It sends $\LL^{1/2}$ to $t$ and on pure objects gives the unsigned
degree polynomial. For the dual stack cohomology the series is
bounded below in weight and locally finite by~\cite[Definition 3.4,
Theorem 4.10 and Corollary 4.13]{DM}. Use coefficients in $\Q((t))$.
Write $p=e_\infty$ for the added source of Section~\ref{sec:frames}.
Extend the skew form by
$\langle a,p\rangle=f\cdot a$ for old degrees $a$. Use basis elements
$z^a$ in the completed algebra of nonnegative dimension vectors,
including the new vertex, with product
\begin{equation}\label{eq:torus}
 z^a z^b=t^{\langle b,a\rangle} z^{a+b}.
\end{equation}
The variables $x^d$ used for coefficient series are ordinary commuting
monomials. Let
\[
 A=1+\sum_{a\ne0}w_t(\cH_0(a))z^a,\qquad
 Z_f(x,t)=\sum_d w_t\bigl(H^\bullet(C_{f,d},\cV_{f,d})\bigr)x^d ,
\]
where $A$ uses only old vertices. Thus $Z_f$ extends the notation
of Section~\ref{sub:reduced} to weights without assuming purity. The ordinary cohomology in $Z_f$
is dual to compactly supported cohomology by self-duality.
For an old series $B$ with constant term one define
\[
 \mathcal F_f(B)=\sum_d [z^{p+d}]\bigl(B z^p B^{-1}\bigr)x^d .
\]
Extraction here uses the indicated basis, with no reordering of the
source past the old variables.

\begin{lemma}\label{lem:conjugate}
One has $Z_f(x,t)=\mathcal F_f(A)$. For a weight $\beta$ on the
old vertices let $A_0^\beta$ denote the slope-zero semistable factor
of $A$. Then $\mathcal F_f(A_0^\beta)$ counts, with the same normalized
ordinary cohomology, framings of slope-zero semistables whose images
lie in no proper subrepresentation of weight zero.
\end{lemma}
\begin{proof}
Apply~\cite[Corollary 4.13]{DM} to the enlarged quiver, with weight
$\beta$ on the old vertices and weight zero at the source. Compare
its zero-slope block with the products obtained by changing the
source weight to $\pm\epsilon$. Work to fixed total degree, modulo
source degree at least two. Take $\epsilon>0$ small enough that distinct
slopes at source weight zero, including those of source degree
one, stay in the same order.
The product of the new factors in each old slope block is the old
factor. Indeed each such product is supported in that old slope,
apart from its unit. Factorization with this support and order is
unique by induction on degree, since after subtracting products
of smaller degrees only one factor can contribute.

Inside the zero block, for $-\epsilon$ the only semistable term
involving the source is the simple at $\infty$. Otherwise the whole
old part is a destabilizing submodule. For $+\epsilon$ the source
terms precede the old terms. In degree $p+d$, $\beta(d)=0$, their
slope is $\epsilon/(1+|d|)$. Testing old subobjects requires precisely
$\beta$-semistability of the old part. Among proper subobjects
containing the source, those of old weight zero destabilize, and
those of negative old weight have smaller slope. All semistables of source degree one in this block are stable. As in Lemma~\ref{lem:frameparity}, removing the
common scalar divides both source terms by $t/(1-t^2)$. If $F$ is
the resulting framed series in the basis $z^{p+d}$, comparison gives
\[
 F A_0^\beta=A_0^\beta z^p .
\]
This proves the second claim. For $\beta=0$ the framing condition
is cyclicity, giving the first claim.
\end{proof}

\subsection{Omitting central rays}
A ray means the positive integral multiples of a primitive nonnegative
vector. Let $\mathcal D$ be a union of rays in $R$. For any old series
$B$ with constant term one put
\[
 B_{\mathcal D}=\exp\bigl((\log B)|_{\mathcal D}\bigr),\qquad
 B^\circ=B B_{\mathcal D}^{-1}.
\]
These are ordinary exponential and logarithm in the completed algebra.
The assignments are multiplicative. Indeed the degrees in $\mathcal D$
are central in the old algebra, and a bracket of total degree in $R$
vanishes by~\eqref{eq:torus}. Apply the Baker--Campbell--Hausdorff
formula. For any series $C$ supported on $R$ besides its unit,
\begin{equation}\label{eq:centralproduct}
 \mathcal F_f(CB)=\mathcal F_f(C)\mathcal F_f(B).
\end{equation}
In fact the conjugation of $z^{p+a}$ by $C$ has the same coefficients
as that of $z^p$, translated by $a$, since the pairings with $a$ vanish.
The right side uses ordinary multiplication.

\begin{proposition}\label{prop:path}
Suppose that for each $a\ne0$ outside $\mathcal D$ and each
$a$-general weight the ordinary BPS cohomology is pure and concentrated
in degrees $k\equiv1-\chi(a)\pmod2$. Then for all $f,d$,
\[
 [x^d]\mathcal F_f(A^\circ)
 \in t^{\chi(d)+f\cdot d}\N[t^{\pm2}].
\]
If in addition these BPS degree polynomials are nonnegative integral
sums of $[r]_t$, the same is true of each coefficient of
$\mathcal F_f(A^\circ)$.
\end{proposition}

\begin{proof}
Fix a bound on total degree. For a real weight $\beta$ factor
$A=A_+^\beta A_0^\beta A_-^\beta$ by positive, zero and negative
weights. Existence follows by grouping slopes in~\cite[Corollary 4.13 and (51)]{DM}
after taking $w_t$, and uniqueness follows by the degree induction
above. For $\beta$ off all walls $\beta(a)=0$ through the bound set
\[
 F_\beta=(A_-^\beta)^\circ z^p ((A_-^\beta)^\circ)^{-1}.
\]
At a general point $\gamma$ of a wall the zero degrees through the
bound lie on one ray, say that of $v$. On crossing from
$\beta(v)>0$ to $\beta(v)<0$, $F_\beta$ changes by conjugation
by $(A_0^\gamma)^\circ$. Indeed the negative factor changes from
$A_-^\gamma$ to $A_0^\gamma A_-^\gamma$ by uniqueness and preservation
of all other signs. The reverse crossing gives inverse conjugation.
On an omitted ray there is no change.

For a retained ray write $A_0^\gamma=B(z^v)$. The weight may be
perturbed along the wall so that the integral kernel is $\Z v$.
With $b_{mk}=\dim\BPS_\gamma^k(mv)$ and $\epsilon_k=(-1)^{k+1}$,
absolute integrality~\cite[(62)]{DM} gives
\begin{equation}\label{eq:rayproduct}
 B(u)=\prod_{m\ge1,\ k\in\Z}\prod_{j\ge0}
 (1-\epsilon_k t^{k+1+2j}u^m)^{-\epsilon_k b_{mk}} .
\end{equation}
Indeed the generator in degree $k+1+2j$ is symmetric in even
degree and exterior in odd degree. The formula uses purity before
forgetting the weights. It is interpreted through the chosen bound.

We prove the assertion for $[z^{p+d}]F_\beta$ simultaneously in
all chambers by induction on $|d|$. The coefficient at $p$ is one.
For $d\ne0$ take as starting weight a small generic perturbation of
\[
 \beta_d(a)=\langle a,p+d\rangle=f\cdot a+\theta_d(a)
\]
preserving all nonzero signs and positive on $d$. This is possible
since $\beta_d(d)=f\cdot d\ge0$. The initial coefficient is zero,
as every nonconstant term of the negative factor and its inverse
has negative weight. Join the starting point to a generic point of
the desired chamber by a straight segment meeting one wall at a time.
Such endpoints exist since only finitely many hyperplanes occur.

At a crossing of the ray of $v$ a contribution from $z^{p+a}$ to
$z^{p+d}$ has $d=a+lv$, $l\ge0$. Its pairing is
$h=\langle v,p+a\rangle=\beta_d(v)$. For a positive-to-negative crossing,
\eqref{eq:torus} gives the multiplier
\[
 [u^l]\left(\frac{B(t^{-h}u)}{B(t^h u)}\right).
\]
The inverse crossing gives the reciprocal series
before extraction. A nonzero $h$ has the starting sign of the wall,
and a straight segment crosses it at most once. Thus in both cases
we extract from the following series, with the empty product for $h=0$.
\begin{equation}\label{eq:cancel}
 \frac{B(t^{-|h|}u)}{B(t^{|h|}u)}
 =\prod_{m\ge1,\ k\in\Z}\ \prod_{0\le j<m|h|}
 (1-\epsilon_k t^{k+1+2j-m|h|}u^m)^{-\epsilon_k b_{mk}} .
\end{equation}
Cancellation in~\eqref{eq:rayproduct} is coefficientwise in the
$t$-adic expansion. Every remaining factor has nonnegative Laurent
polynomial coefficients. The coefficient at $u^l$ has parity
$\chi(lv)+lh$ in $t$, since each input of size $m$ has parity
$\chi(mv)+mh$ and the skew form vanishes on the ray. Moreover
\[
 \chi(a)+f\cdot a+\chi(lv)+lh\equiv\chi(d)+f\cdot d\pmod2 .
\]
For $l>0$ the old coefficient is covered by induction. The $l=0$
term keeps the previous coefficient unchanged. This proves the
first assertion upon ending in the all-negative chamber, where
$A_-^\beta=A$.

For the last assertion take $h\ne0$. For each $m$ the generators
in~\eqref{eq:cancel} have character
$[m|h|-1]_t\sum_k b_{mk}t^k$. By parity they all use the same
symmetric or exterior convention for this $m$. Under the additional
hypothesis this is the character of a finite-dimensional
$\mathfrak{sl}_2$-module. Its symmetric and exterior powers, their
tensor products and finite sums are again such modules. The same
induction therefore proves the character assertion.
\end{proof}

\subsection{The diagonal and strip factors}
\begin{proof}[Proof of Theorem~\ref{thm:factor}]
Return to \textup{(H1)--(H2)}. By Theorem~\ref{thm:crystal} and
duality, $Z_f$ agrees with the degree series of Section~\ref{sub:reduced}.
Take $\mathcal D=(R\cap\N^{Q_0})\setminus\{0\}$ and put
\[
 A_{\rm nc}=A^\circ,\qquad
 \Theta_{Q,f}(x,t)=\mathcal F_f(A_{\rm nc}).
\]
Theorem~\ref{thm:all} and the primitive decomposition in
Theorem~\ref{thm:walls}\textup{(1)} give both hypotheses of
Proposition~\ref{prop:path}. This proves the character and parity
claims.

Choose a weight separating the rays as in Section~\ref{sec:pure}.
In its ordered product the radical factors commute with all old
degrees. Each of their logarithms is exactly the projection of
$\log A$ to that ray, since every bracket in radical total degree
vanishes. Theorems~\ref{thm:diagonal} and~\ref{thm:walls} determine
all their ordinary BPS degree polynomials. Write
\[
 U_{n\delta}(t)=t^{-3}+(b+i-3)t^{-1}+it\quad(n\ge1),
 \qquad U_v(t)=t^{-1}\quad(v\in\mathcal S).
\]
The other radical polynomials vanish. In the strip case take ordinary
cohomology of~\eqref{eq:relstrip} and use $H^\bullet(\A^1,\Q)=\Q$.
For $u_{vk}=[t^k]U_v(t)$ and $L_v=f\cdot v$, we obtain
\begin{equation}\label{eq:refined}
 Z_f(x,t)=\Theta_{Q,f}(x,t)
 \prod_{v\in\mathcal S\ \cup\ \Z_{>0}\delta}
 \ \prod_{k:\,u_{vk}\ne0}\ \prod_{j=0}^{L_v-1}
 (1-t^{k+1+2j-L_v}x^v)^{-u_{vk}} .
\end{equation}
Indeed apply Lemma~\ref{lem:conjugate} and~\eqref{eq:centralproduct},
then~\eqref{eq:cancel} to each central ray acting on $z^p$.
All $k$ here are odd. At $t=1$ the exponent contributed at $n\delta$
is $-n|f|(b+2i-2)$, giving~\eqref{eq:classical}.
\end{proof}

\paragraph{The quantum theta function.}
Set $N=\Z^{Q_0}$,
$L=N\oplus N^*$, $p=(0,f)$ and $s=t^{-1}$. Here $N^*=\Hom(N,\Z)$, and $f$ acts by the dot product. Use the cone
$\R_{\ge0}^{Q_0}\oplus0$ and the form
\[
 \omega((a,m),(b,n))=\langle a,b\rangle+n(a)-m(b).
\]
Thus $z^az^b=s^{\omega(a,b)}z^{a+b}$ gives our product, with
$p$ playing the role of the source. Put $\pi(x)(a)=\omega(a,x)$
for $a\in N$, writing $L_\R=L\otimes_\Z\R$. For generic $x_\pm\in L_\R$ with
$\pm\pi(x_\pm)(e_j)>0$ for every $j$, we claim that
\[
 \vartheta_{p,x_-}= A_{\rm nc}z^p A_{\rm nc}^{-1}
  =\sum_d ([x^d]\Theta_{Q,f}(x,t))z^{p+d}
\]
for the diagram of~\cite[Theorem 2.13, p.~21]{DMan} with incoming
walls $(e_j^{\omega\perp},\Psi_s(z^{e_j}))$. Here
$e_j^{\omega\perp}=\{x:\omega(e_j,x)=0\}$ and
$\log\Psi_s(u)=\sum_{l\ge1}(-1)^{l-1}u^l/(l(s^l-s^{-l}))$.

Indeed, factor $A_{\rm nc}=g_+g_0g_-$ according to positive, zero
and negative $\pi(x)$-weights. This factorization is unique by
induction on total degree. At each finite order subdivide the weight
hyperplanes by the signs of all degrees up to that order. For each degree $d$ subdivide $\pi(x)(d)=0$ through
order $|d|$ and attach the exponential of the degree-$d$ term
of $\log g_0$ to the closure of each open facet, omitting identity
terms. At a general crossing these commute and give $g_0$. This gives finitely many walls at each order.
Crossing from positive to negative, the values of $g_+$ before and
after crossing are $g_+g_0$ and $g_+$ evaluated on the wall, by
uniqueness. Thus the products of~\cite[(14)--(16), pp.~17--18]{DMan}
telescope to $g_+(\mathrm{end})^{-1}g_+(\mathrm{start})$, giving
consistency and the product $A_{\rm nc}$ from $x_+$ to $x_-$.

By the factorization in Proposition~\ref{prop:path}, $g_0$ on a
facet is the semistable ray factor after deletion. A conical wall of
degree $d$ is incoming precisely when its support contains $d$.
In radical degrees its logarithm vanishes by the deletion defining
$A_{\rm nc}$. Suppose $d\notin R$ is off the vertex rays. Since
$\pi(d)=\theta_d$, points in the interior of an incoming facet
sufficiently close to $d$ give admissible weights in degree $d$.
The degree-$d$ logarithm then vanishes by
Proposition~\ref{prop:nonrad} and the ray projection argument
following~\eqref{eq:ray}, applied to the dual stack series with
the twist~\eqref{eq:torus}. Indeed, if $d=mv$ with $v$ primitive,
the two perturbations of Section~\ref{sec:height} restrict to the
same construction for every $lv$, $1\le l\le m$, since
$\operatorname{span}\{\delta,lv\}$ and the prescribed signs are
unchanged and the test boxes shrink. No $e_j$ lies in $R$, since applying
Lemma~\ref{lem:detect} to the vertex simple would contradict
Proposition~\ref{prop:strip}. The vertex terms are constant across the facets of each vertex hyperplane and can be combined into one full wall. Its factor, from~\eqref{eq:rayproduct} with only the vertex
BPS line in degree zero, is
$\prod_{k\ge0}(1+t^{2k+1}z^{e_j})=\Psi_s(z^{e_j})$
by~\cite[(18), p.~22]{DMan}. More precisely, take $L_0=L$ and denominator one in~\cite{DMan}.
Under $s\mapsto t^{-1}$ the standard quantum torus Lie algebra
embeds in $\bigoplus_{0\ne d\in\N^{Q_0}}\Q((t))z^d$ with the
commutator bracket. Orthogonal degrees commute, so
\cite[Theorem 2.13]{DMan} compares the path products in this larger
algebra. We can therefore use the standard diagram for theta functions.

Finally $\vartheta_{p,x_+}=z^p$ even when some $f_j=0$.
For $f=0$ this is the unit. Otherwise a broken line $\gamma$ ending at $x_+$ starts with exponent $p$. On a segment of exponent $v$ its velocity is $-v$ by~\cite[Section 3.1]{DMan}. The quantity
$\omega(v,\gamma)$ is constant, including across bends since each
increment is orthogonal to the bending point. On the initial segment
a point is $x_++\sum_i l_i(p+a_i)$ with $l_i\ge0$ and
$a_i\in\N^{Q_0}$, by following the segments backwards. Thus
the constant is at most $\omega(p,x_+)$ since $\omega(p,a_i)\le0$.
A bend would give a final exponent $p+a$ with $a\ne0$ nonnegative,
hence a strictly larger value at $x_+$. The claim now follows from
\cite[Theorem 3.2, p.~28]{DMan}.

To compare with~\cite[Theorems 7.1 and 7.2]{Tang}, the incoming
vectors $e_j$ are primitive and $\omega(e_j,(0,e_j^*))=1$ for the
dual basis $e_j^*$. With parameter $s$, the factor
$E(-z^{e_j})$ in~\cite[(2.1)]{Tang} is precisely $\Psi_s(z^{e_j})$,
so all incoming coefficients are the trivial character $1$.
Inverting $s$ preserves each Lefschetz character. This gives the
same character property as Proposition~\ref{prop:path} for the
theta coefficients in Theorem~\ref{thm:factor}.

\section{Coloured plane partitions}\label{sec:colours}
We now allow \emph{all} finite abelian subgroups of $\mathrm{SL}_3(\C)$.
The proof of the reduced statement requires purity only away from
the diagonal. For these groups a choice of one of the three
coordinates suffices in each such dimension.

\subsection{The two series}
Use the characters and colours of Section~\ref{sub:reduced}. Since
the action is faithful, $a,b',c$ generate $\Gamma$. Write $X,Y,Z$
for the three endomorphisms of a $\Gamma$-graded space given by
the arrow families of the three respective degrees. Use trace
potential $\Tr(ZYX-YZX)$, as in~\cite[(14)]{DOS}. Differentiating
gives the three commutation relations. There are three arrows in
and out at each vertex, counting loops, so $\delta\in R$ and
$\chi(\delta)=-2r$.

For $f=e_0$ put $H_G(x,y)=Z_f(x,-y)$ using the weight convention
of Section~\ref{sec:positive}. Thus its $x^d$ coefficient is
\[
 \sum_{k,l}(-1)^k y^l\dim\operatorname{Gr}^W_l
 H^k(C_{e_0,d},\cV_{e_0,d}).
\]
This is the character of~\cite[Definitions 4.3--4.4]{DOS}.
Scaling the $X$ arrows gives the trace weight one and preserves
the framed opens. The unnormalized global vanishing cohomology has
trivial monodromy by this action (compare~\cite[Section 4.4,
footnote 4]{DOS}). The virtual shift is recorded in $y$.
Choose a weight $\beta$ close to $(r-1,-1,\ldots,-1)$ with integral
kernel $\Z\delta$ and $\beta(\delta)=0$. In dimensions $n\delta$
use the same character for the smooth framed moduli of
Lemma~\ref{lem:conjugate} at slope zero, and include the constant
term one. This defines $P_G(x,y)$ of~\cite[Section 4.4, before (22)]{DOS}.
Indeed one can work with rational perturbations preserving the
signs on any prescribed box. The resulting characters are independent
of the perturbation since the ray is central.

More explicitly take $\mathcal D=\Z_{>0}\delta$. Since every bracket
in these degrees vanishes, projecting $\log A$ onto $\mathcal D$
in the product for $\beta$ gives $\log A_0^\beta$. Thus
Lemma~\ref{lem:conjugate} and~\eqref{eq:centralproduct} give
\begin{equation}\label{eq:dos}
 P_G(x,-t)=\mathcal F_{e_0}(A_{\mathcal D}),\qquad
 H_G(x,-t)/P_G(x,-t)=\mathcal F_{e_0}(A^\circ).
\end{equation}
The $x$-series in these identities multiply by ordinary convolution in $\Z[t^{\pm1}][[x]]$, since the framed coefficients are finite-dimensional and the denominator has constant term one.
The skew twist is also trivial when either old degree is a multiple
of $\delta$. The interaction with the source has already been taken
into account in Lemma~\ref{lem:conjugate}.

\subsection{Purity off the diagonal}
\begin{lemma}\label{lem:colour}
For a nonconstant dimension vector $d$ of the abelian McKay quiver
and any $d$-general weight, ordinary BPS cohomology is pure of
half-Tate type and has parity $1-\chi(d)$.
\end{lemma}
\begin{proof}
We adapt the nilpotent restriction of~\cite[Section 4.6, (25)--(26)]{DOS}.
Choose a step under which $d$ is not translation invariant.
Such a step exists by generation of $\Gamma$. Permute the letters
so it is $c$, and let $l$ be the order of $c$. This changes the
trace at most by a sign, absorbed by negating one arrow family.

On a semistable critical representation, $Z^l$ has degree zero and
commutes with all arrows. Its generalized eigenspaces are graded
direct summands. Each has weight zero and therefore has dimension
proportional to $d$ by generality. On a summand with nonzero
eigenvalue, $Z$ acts invertibly, so the dimensions there are invariant
under translation by $c$. This is impossible for a nonzero multiple
of $d$. Hence $Z$ is nilpotent throughout the semistable critical
locus. Restricting the vanishing cycles to $Z$-nilpotent
representations does not change their cohomology on this open.

On the full stack restrict the ambient vanishing cycles to the
$Z$-nilpotent locus. This is a Serre condition, as nilpotence
passes to subquotients and extensions. Reduce along the $X$ arrows,
of total dimension $h=\sum_{\rho\in\Gamma}d_\rho d_{\rho+a}$.
The restriction comes from the base of this vector bundle, so
\cite[Corollary 6.7]{DP} gives, as in~\eqref{eq:reduction}, the dual
normalized compactly supported cohomology
\[
 \LL^{-\chi(d)/2-h}\otimes
 H_c^\bullet\bigl([\{(Y,Z):YZ=ZY,\ Z\text{ nilpotent}\}/G_d],\Q\bigr)\dual .
\]
This uses restriction \emph{after} taking ambient vanishing cycles.
The coefficient of $X$ is the commutator, paired perfectly by trace
because $b'+c=-a$.

There are finitely many graded nilpotent Jordan types for $Z$.
Indeed one may choose homogeneous chain generators of length $j$
by lifting homogeneous bases of
$\ker Z^j/(\ker Z^{j-1}+Z\ker Z^{j+1})$. Their chains form a Jordan
basis. At fixed type the commuting choices of $Y$ form a vector
space. The stratum is its quotient by the graded automorphism group
of the Jordan module. The group is an extension of a product of
general linear groups on the multiplicity spaces by a unipotent
group. In fact the indecomposables are the graded chains, with
endomorphisms scalar modulo their nilpotent radical. Passing to the
semisimple quotient of the graded endomorphism algebra gives the
matrix blocks for chains of equal length and starting colour, with
kernel on units equal to one plus the radical. The classifying
space thus has even Tate cohomology by the Chern class description.
The vector bundle formula and duality give pure even Tate compactly
supported cohomology of each stratum. Filtering by orbit closures
of $Z$ yields the same assertion for the union, since odd groups
vanish and each even degree is an extension of pure Tate structures
of that degree.

The displayed twist gives parity $\chi(d)$. Restricted wall crossing
\cite[Corollary 4.13]{DM} makes the semistable term a summand of
this full restricted term. It agrees with the unrestricted semistable
term by the nilpotence argument above. Perturbing off the other hyperplanes
as in Section~\ref{sec:pure}, we can now use ordinary unrestricted
integrality~\cite[(62)]{DM}. The summand
$\LL^{1/2}\otimes\BPS_\theta(d)$ for the chosen
$d$-general weight $\theta$ gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:colours}]
Apply Proposition~\ref{prop:path} with $\mathcal D=\Z_{>0}\delta$
using Lemma~\ref{lem:colour}. By~\eqref{eq:dos} the coefficient
at $x^d$ of the quotient at $y=-t$ belongs to
$t^{d_0+\chi(d)}\N[t^{\pm2}]$. Substitution $t=-y$ gives the
claimed polynomials.

For the classical statement, \cite[(13), (18) and Proposition 4.5]{DOS}
give
\[
 H_G(x,1)=\sum_\lambda(-1)^{d_0(\lambda)+\chi(d(\lambda))}
 x^{d(\lambda)},\qquad P_G(x,1)=M(-x^\delta)^r .
\]
The fixed-point argument of Section~\ref{sec:frames} also gives
the first identity directly. Here the path classes at the trivial
character are monomials in the three commuting letters, and the nonempty
blocks of fixed endpoint and weight for the volume-preserving torus
are free of rank one over $\C[XYZ]$. The least monomial is obtained
by subtracting the minimum of the three exponents from each.
Thus the fixed quotients are exactly the indicated lower ideals.
Since $\delta\in R$ and $\chi(\delta)$ is even, the sign at $d+n\delta$
is $(-1)^n$ times that at $d$. Removing the signs in the product
identity consequently gives
$Z^G(x)=M(x^\delta)^r\sum_d h_d(1)x^d$.
\end{proof}

\subsection{The multiplication convention}
\begin{example}\label{ex:printed}
If the quotient in~\cite[Definition 4.6, (24)]{DOS} is taken using
the multiplication printed in Definition~4.3 there,
$x^u\star x^v=y^{\chi_Q(u,v)}x^{u+v}$, the second assertion of
Theorem~\ref{thm:colours} fails. The form in this multiplication
is the ordinary Euler form defined after~\cite[(13)]{DOS}. For
example $\chi_Q(e_0,\delta)=-2$, whereas the skew pairing is zero.

Take $G=\mu_3(1,1,1)$ and $d=e_0+\delta=(2,1,1)$.
Write $H_a=[x^a]H_G$ and $P_a=[x^a]P_G$. We have
\[
 H_{e_0}=1,\qquad
 H_d=H_\delta=P_\delta=-y^{-3}(1+y^2+y^4).
\]
Indeed in dimension $\delta$ semistability near $(2,-1,-1)$
is generation at vertex zero, so a nonzero framing gives the
same space in both series. In either dimension $\delta$ or $d$,
let $v$ be the cyclic vector at zero. On the critical locus choose
a coordinate operator $U$ with $Uv\ne0$. The other two operators
are scalar multiples of $U$ on $v$ and therefore on the entire
module by commutativity and cyclicity. The successive powers of
$U$ on $v$ up to the dimension minus one form a basis. The only
remaining relation is $U^3v=\lambda v$ in dimension $\delta$, or
$U^4v=\lambda Uv$ in dimension $d$, by the colours. Conversely
these equations define the cyclic families over each chart, also
over nonreduced bases since the chosen basis is invertible there.
Replacing $U$ by $sU$ multiplies $\lambda$ by $s^3$. Both critical
schemes are thus the total space of $\OO_{\PP^2}(-3)$. They are
smooth and simply connected, so the normal quadratic normalization
of Lemma~\ref{lem:cycles} gives the stated ordinary weight polynomial.

For $S\star P_G=H_G$ we therefore get
\[
 [x^d]S=(1-y^{-2})P_\delta,\qquad
 (-y)^{-(d_0+\chi(d))}[x^d]S=q^4-q ,
 \qquad q=y^2 .
\]
Here $\chi(d)=-9$. The skew or ordinary series quotient instead
gives zero in this degree.
\end{example}

\pdfbookmark[1]{Acknowledgements}{ack}
\section*{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify calculations, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.

\begingroup

\pdfbookmark[1]{References}{refs}
\linespread{1.00}
\endgroup

\medskip
\noindent\begin{minipage}{\linewidth}
\normalsize\raggedright
\textbf{Yexu Xing}\\[3pt]
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par
\end{document}